\documentclass[12pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[protrusion=false]{microtype}
\DeclareFontFamilySubstitution{TS1}{cmr}{lmr}
\usepackage[margin=2.6cm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[font=small,justification=raggedright,singlelinecheck=false]{caption}
\newcommand{\tablerules}{%
  \setlength{\heavyrulewidth}{.06em}%
  \setlength{\lightrulewidth}{.035em}%
  \setlength{\cmidrulewidth}{.03em}%
  \renewcommand{\arraystretch}{1.22}}
\definecolor{ink}{RGB}{21,43,59}
\definecolor{accent}{RGB}{15,69,83}
\definecolor{citegreen}{RGB}{0,99,56}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=citegreen,
            urlcolor=black,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={The periodic tiling conjecture in \unichar{8477}\unichar{178}},
  pdfauthor={Heng Li and Zhiwei Zhang},
  pdfsubject={Periodic tilings of the plane by translations},
  pdfkeywords={periodic tiling conjecture, translational tilings, planar tiles}
}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi

\makeatletter
\renewcommand{\@maketitle}{%
  \vspace*{-44.7pt}%
  \begingroup\centering
    {\LARGE \@title\par}%
    \vskip 1.5em
    {\large \@author\par}%
  \endgroup}
\let\paper@cite\@cite
\renewcommand{\@cite}[2]{\textcolor{citegreen}{\paper@cite{#1}{#2}}}
\makeatother
\renewenvironment{abstract}{%
  \par\small\vspace{7.5pt}%
  {\centering\bfseries\abstractname\par}%
  \nobreak\vspace{1.2pt}%
  \setlength{\leftskip}{\leftmargini}%
  \setlength{\rightskip}{\leftmargini}%
  \setlength{\parindent}{1.5em}%
}{\par}
\newtheorem{theorem}{Theorem}
\newtheorem*{question}{Question}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\Span}{span}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Grebik}{Greb\'{\i}k}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{DOI}}

\title{The periodic tiling conjecture in $\R^2$}
\author{Heng Li\quad and\quad Zhiwei Zhang}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We disprove the periodic tiling conjecture in $\R^2$. We construct
a finite union of bounded axis-parallel rectangles which tiles the
plane by translations but admits no tiling with two linearly
independent periods.

On the other hand, we show that every bounded measurable planar tile
of positive area admits a tiling with a nonzero period. In fact, the
set of centers can be chosen to be a finite disjoint union of lattice
cosets, with all the lattices containing a common nonzero vector.
A key step is to show that every planar tile admits a tiling whose
set of centers has an orthogonal projection of finite~local~complexity.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $E\subset\R^2$ be a bounded measurable set of positive area, and
let $\Lambda\subset\R^2$ be countable. We say that the translates
$E+\lambda$, $\lambda\in\Lambda$, \emph{tile the plane} if almost
every point belongs to exactly one of them. Equivalently,
\[
 \sum_{\lambda\in\Lambda}\one_E(x-\lambda)=1
 \qquad\text{for almost every }x\in\R^2,
\]
where $\one_E$ denotes the indicator function of $E$. We call $E$
a \emph{tile} and $\Lambda$ a \emph{tiling set} for $E$. The elements
of $\Lambda$ are called the \emph{centers} of the tiling.

A vector $v\in\R^2$ is a \emph{period} of the tiling if
$\Lambda+v=\Lambda$. A tiling is \emph{fully periodic} if it has
two linearly independent periods.

For instance, the usual tiling of the plane by unit squares has
periods $(1,0)$ and $(0,1)$. Suppose we shift a single row half a
unit to the right (Figure~\ref{fig:row-shift}). This is the only row
out of alignment with both of its neighbors, so every period must
preserve it. Thus the periods of the resulting tiling are precisely
the integer multiples of $(1,0)$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1bp}
\newcommand{\squarepatch}[1]{%
  \begin{picture}(160,96)
    \put(0,40){\color{accent!15}\rule{160bp}{16bp}}
    \color{ink}
    \linethickness{0.45bp}
    \multiput(0,8)(0,16){6}{\line(1,0){160}}
    \multiput(4,0)(16,0){10}{\line(0,1){40}}
    \multiput(4,56)(16,0){10}{\line(0,1){40}}
    \multiput(#1,40)(16,0){10}{\line(0,1){16}}
  \end{picture}}
\begin{picture}(384,96)
  \put(0,0){\squarepatch{4}}
  \put(192,45){\makebox(0,0)[b]{$\xrightarrow{\ (1/2,0)\ }$}}
  \put(224,0){\squarepatch{12}}
\end{picture}
\caption{Shifting the shaded row of unit squares half a unit to the
right reduces the group of periods from $\Z^2$ to $\Z(1,0)$.}
\label{fig:row-shift}
\end{figure}

By shifting the row back, we recover a fully periodic
tiling by the same tile. More generally, the \emph{periodic tiling
conjecture} asks whether every tile admits at least one fully
periodic tiling. In dimension $d$, full periodicity means the
existence of $d$ linearly independent periods.

In 1974, Stein~\cite[p.~455]{St} posed this problem for finite tiles
in $\Z^d$. In 1996, Lagarias and Wang~\cite[p.~346]{LW} asked the
corresponding question for regions in $\R^d$. We refer the reader
to Greenfeld~\cite{Gr} for a survey.

In one dimension, every tiling by a bounded tile is periodic.
Newman~\cite{N} proved this for $\Z$ by reducing the problem to one
on a cyclic group~\cite[Lemma~1.3]{CM}. On the real line, Lagarias
and Wang~\cite[Theorem~1(i)]{LW} established this result for tiles
whose boundaries have measure zero. For general measurable tiles,
the same conclusion follows from Kolountzakis and
Wang~\cite[Theorem~1(i)]{KW} with all weights equal to one.
Indeed, any two sufficiently close translates overlap in a set of
positive measure. Thus the centers are uniformly separated, which
gives the required density bound.

In $\Z^2$, Bhattacharya~\cite[Theorem~1.1]{B} showed that every
finite tile admits a fully periodic tiling. Greenfeld and
Tao~\cite[Theorem~1.3(i)]{S} obtained a structural result for
every tiling by such a tile. Namely, the tiling set is a finite
disjoint union of sets, each with a nonzero period. The directions
of these periods may differ.

In sufficiently high dimensions, Greenfeld and
Tao~\cite[Corollaries~1.6 and~1.7]{GT} constructed counterexamples to
the conjecture in both $\Z^d$ and $\R^d$. In the Euclidean case, one
can even choose a connected tile~\cite[Theorem~1.2]{GK}. Greenfeld
and Tao~\cite[Question~10.2]{GT} singled out the cases of $\Z^3$ and
$\R^2$. The conjecture has since been disproved in $\Z^3$~\cite{O}.\looseness=-1

In the plane, several positive results are known under additional
hypotheses on the tile. Girault-Beauquier and Nivat~\cite{GN} and
Kenyon~\cite{K1,K2} proved the conjecture for topological disks
whose boundaries have measure zero. The case of rational polygonal
tiles was settled by de Dios Pont, \Grebik, Greenfeld and
Madrid~\cite[Theorem~1.1]{R}.

One can also impose a condition on the tiling set. Recall that a set
$A$ has \emph{finite local complexity} (FLC) if $A-A$ meets every
bounded set in only finitely many points. De Dios Pont et al.~\cite[Theorem~1.1]{AP} showed that if an axis-parallel polygonal
tile admits a tiling set with FLC, then it admits a fully periodic
tiling. Chen~\cite[Theorem~A]{Ch} extended this result to arbitrary
bounded measurable planar tiles.

\noindent In view of Chen's theorem, it is natural to ask whether the FLC
hypothesis can be dropped.\looseness=-1

\begin{question}[Greenfeld and Tao~{\cite[Question~10.2]{GT}}, planar case]
Let $E\subset\R^2$ be a bounded measurable set of positive area.
If $E$ tiles the plane by translations, must $E$ admit a fully
periodic tiling?
\end{question}

\noindent Our first result answers this question in the negative.

\begin{theorem}\label{thm:sharp}
There exists a finite union $E$ of bounded axis-parallel rectangles
such that $E$ tiles the plane by translations but admits no fully
periodic tiling.
\end{theorem}

How much periodicity can one guarantee by a suitable choice of the
tiling set?
For axis-parallel polygonal tiles, de Dios Pont et al.~\cite[Theorems~1.3 and~12.2]{AP}
showed that one can always find a tiling with a nonzero period.
Moreover, the tiling set can be chosen to be a finite union of
lattice cosets.

\noindent Our second result extends both conclusions to arbitrary bounded
measurable planar tiles.

\begin{theorem}\label{thm:structure}
Let $E\subset\R^2$ be a bounded measurable tile of positive area.
Then $E$ admits a tiling with a nonzero period. More precisely, in
suitable orthonormal coordinates, $E$ admits a tiling set of the form
\begin{equation}\label{eq:cosets}
 \Lambda=\bigsqcup_{i=1}^m(D_i+\mathcal L_i),\qquad
 \mathcal L_i=\Z(0,t)+\Z(a,s_i),
\end{equation}
where $a,t>0$ and $s_1,\ldots,s_m\in\R$. Each $D_i$ is a finite
subset of $\R^2$ whose elements are pairwise distinct modulo
$\mathcal L_i$.
\end{theorem}

Since $(0,t)\in\mathcal L_i$ for every $i$, we have
$\Lambda+(0,t)=\Lambda$. For the tile constructed in the proof of
Theorem~\ref{thm:sharp}, one can take $m=2$ in~\eqref{eq:cosets}.

For a planar tile $E$, let $\mathcal T(E)$ denote the family of all
tiling sets for $E$. For $\Lambda\in\mathcal T(E)$, write
\[
 \Per(\Lambda)\mathrel{:=}\{v\in\R^2:\Lambda+v=\Lambda\}
\]
for the group of periods of $\Lambda$. We then have
\begin{equation}\label{eq:sharp-periods}
 \min_{E\ \text{a planar tile}}\ \max_{\Lambda\in\mathcal T(E)}
 \dim_{\R}\Span_{\R}\Per(\Lambda)=1.
\end{equation}
Theorem~\ref{thm:structure} gives the lower bound, and the example
in Theorem~\ref{thm:sharp} shows that it is sharp.

\smallskip
\noindent In Section~\ref{sec:tile}, we construct the tile of
Theorem~\ref{thm:sharp} and exhibit a tiling with a vertical period.
In Section~\ref{sec:obstruction}, we complete the proof of
Theorem~\ref{thm:sharp} by two counting arguments, one involving
endpoints and the other involving corners. In Section~\ref{sec:common},
we deduce Theorem~\ref{thm:structure} from
Propositions~\ref{prop:decomposition} and~\ref{lem:target}. The main
point is to show that the periodic families of translates obtained
from these propositions have a common vertical period. The proofs
of the two propositions occupy Sections~\ref{sec:projection},
\ref{sec:stable} and~\ref{sec:retile}.

In Section~\ref{sec:projection}, using finite differences and
vertical averaging, we show that every planar tile admits a tiling
set whose orthogonal projection onto some line has FLC
(Proposition~\ref{prop:flc}). In Section~\ref{sec:stable}, we use
this result to decompose the plane into finitely many periodic
regions, proving Proposition~\ref{prop:decomposition}. In
Section~\ref{sec:retile}, we prove Proposition~\ref{lem:target} by
showing that each of these regions can be retiled by a fully
periodic family of translates. Finally, in Section~\ref{sec:model},
we return to the example of Section~\ref{sec:tile} and use
Theorem~\ref{thm:structure} to obtain an integer model for general
planar tiles.

\section{A tile and a tiling}\label{sec:tile}

In this section we construct a tile $\Omega_\star$ which admits a
tiling with period $(0,1)$. Suppose that $\Omega_\star$ admits a
fully periodic tiling. By counting endpoints, we shall see that
every vertical period must have rational length
(Section~\ref{sec:count}). By counting corners, however, we obtain
a vertical period of irrational length (Section~\ref{sec:cut}).

\subsection{The tile}
Let $\alpha=\sqrt2/2$. We start with pairs of rectangular columns
of equal height. The two columns in each pair have the same width,
either $\alpha$ or $1-\alpha$. Cutting the rightmost column and
moving its lower piece upwards doubles its number of corners without
changing the length of any vertical section (Figure~\ref{fig:columns}).

\begin{figure}[htbp]
\centering
\definecolor{axes}{RGB}{36,56,76}
\definecolor{fixededge}{RGB}{46,96,121}
\definecolor{fixedfill}{RGB}{206,227,236}
\definecolor{lastedge}{RGB}{153,67,22}
\definecolor{stayfill}{RGB}{255,231,193}
\definecolor{movefill}{RGB}{236,136,62}
\tikzset{tileplot/.style={x=.45bp,y=.69bp,font=\footnotesize,text=axes},
  ordinary/.style={draw=fixededge,fill=fixedfill,line width=.54bp},
  lastcol/.style={draw=lastedge,line width=.65bp},
  axis/.style={axes,->,>=stealth,line width=.52bp},
  guide/.style={axes!30,line width=.36bp,dash pattern=on 1.5bp off 2bp},
  callout/.style={text=lastedge,font=\footnotesize,anchor=east,inner sep=1.8bp},
  leader/.style={draw=lastedge,line width=.48bp,line join=round}}
\newcommand{\samplecolumns}[1]{%
  \pgfmathsetmacro{\widebase}{64*sqrt(2)/2}
  \pgfmathsetmacro{\slimbase}{64-\widebase}
  \pgfmathsetmacro{\cutlevel}{22*sqrt(2)/2}
  \pgfmathsetmacro{\raiseby}{\cutlevel*345/441}
  \draw[guide] (0,87) -- (409,87);
  \draw[guide] (0,174) -- (409,174);
  \draw[axis] (-4,0) -- (427,0) node[right] {$x$};
  \draw[axis] (0,-4) -- (0,185) node[above] {$y$};
  \node[below left,inner sep=3bp] at (0,0) {$0$};
  \draw[axes] (-2.5,87) -- (0,87) node[left=3bp] {$\tfrac12$};
  \draw[axes] (-2.5,174) -- (0,174) node[left=3bp] {$1$};
  \path[ordinary] (0,87) rectangle ++(\widebase,22);
  \path[ordinary] (\widebase,87) rectangle ++(\slimbase,22);
  \path[ordinary] (74,130) rectangle ++(\slimbase,22);
  \path[ordinary] (98,0) rectangle ++(\widebase,22);
  \path[ordinary] (154,58) rectangle ++(\slimbase,22);
  \path[ordinary] (192,43) rectangle ++(\slimbase,22);
  \path[ordinary] (213,{87+\raiseby}) rectangle ++(\widebase,22);
  \path[ordinary] (275,145) rectangle ++(\slimbase,22);
  \path[ordinary] (299,\raiseby) rectangle ++(\widebase,22);
  \foreach \x in {76,231}
    \node[text=axes!82] at (\x,73) {$\cdots$};
  \path[fill=stayfill] (380,\cutlevel) rectangle ({380+\slimbase},22);
  \ifnum#1=0
    \path[fill=movefill] (380,0) rectangle ++(\slimbase,\cutlevel);
    \draw[lastcol] (380,0) rectangle ++(\slimbase,22);
    \draw[lastedge,line width=.68bp,dash pattern=on 1.5bp off 1.1bp]
        (370,\cutlevel) -- (409,\cutlevel);
    \node[callout] (cut) at (336,55) {Cut line};
    \draw[leader] (cut.east) -- (350,55) -- (370,\cutlevel);
    \node[font=\small] at (212,-25) {(a) Before the cut};
  \else
    \draw[lastcol] (380,\cutlevel) rectangle ({380+\slimbase},22);
    \path[lastcol,fill=movefill] (380,109) rectangle ++(\slimbase,\cutlevel);
    \draw[lastedge,->,>=stealth,line width=.8bp,dash pattern=on 2bp off 1.5bp]
      (410,{\cutlevel/2}) -- (410,{109+\cutlevel/2});
    \node[callout] (raised) at (364,{109+\cutlevel/2}) {Moved up};
    \draw[leader] (raised.east) -- (379,{109+\cutlevel/2});
    \node[callout] (still) at (336,55) {Kept fixed};
    \draw[leader] (still.east) -- (350,55) -- (379,{11+\cutlevel/2});
    \node[font=\small] at (212,-25) {(b) After the cut and translation};
  \fi
}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[tileplot]
  \begin{scope}
    \samplecolumns{0}
  \end{scope}
  \begin{scope}[xshift=228bp]
    \samplecolumns{1}
  \end{scope}
\end{tikzpicture}}
\caption{Construction of $\Omega_\star$. Only five of the $210$ pairs of columns are shown.}
\label{fig:columns}
\end{figure}

A column of type $t$ and index $n\in\Z$ has base $n+I_t$, where
$I_0=[0,\alpha)$ and $I_1=[\alpha,1)$. The two leftmost columns in
Figure~\ref{fig:columns} have index $0$.

The identity $3\cdot5=1+2\cdot7$ allows us to split a $3\times5$
array into a single cell and two groups of seven
(Appendix~\ref{app:tables}). We need two base-$p$ digits for each
$p=3,5,7$, so we set
\[
 k=3^2\cdot5^2\cdot7^2=11025,\qquad N=6k.
\]

Write $\Z_m=\Z/m\Z$ and let $[a]_m$ be the least nonnegative residue
of $a$ modulo $m$. For $t=0,1$, let $\mathcal B_t$ consist of the
multiples of $4$ in $[0,4k)$ satisfying the conditions in
Table~\ref{tab:types}. The indices of type $t$ are
\[
 S_t=\{n(b,d):b\in\mathcal B_t,\ d\in\{0,1+t\}\},\qquad
 n(b,d)=
 \begin{cases}
 N,&(b,d)=(0,2),\\
 b+dk,&\text{otherwise}.
 \end{cases}
\]
Moving the column of index $2k$ to $N=6k$ makes it the rightmost
column. We retain $d=2$ since $N\equiv2k\pmod{4k}$.

\begin{table}[htbp]
\centering
\small\tablerules
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}\hspace{1em}}cccccc@{\hspace{1em}}}
 \toprule
 \multicolumn{3}{c}{Column pair} & \multicolumn{3}{c}{Conditions on $b$}\\
 \cmidrule(r{.8em}){1-3}\cmidrule(l{.8em}){4-6}
 $t$ & $I_t$ & $d$ & $p=3$ & $p=5$ & $p=7$\\
 \midrule
 $0$ & $[0,\alpha)$ & $0,1$ & $3\mid b$ & $5\mid b$ & $[b]_{49}<7$\\
 $1$ & $[\alpha,1)$ & $0,2$ & $[b]_9<3$ & $[b]_{25}<5$ & $7\mid b$\\
 \bottomrule
\end{tabular*}
\caption{Each $b\in\mathcal B_t$ gives a pair of columns indexed by the two values of $d$.}
\label{tab:types}
\end{table}

For $p=3,5,7$ there are $p$ choices for $b$ modulo $p^2$ in either
type. The Chinese remainder theorem gives $|\mathcal B_t|=3\cdot5\cdot7=105$
and hence $|S_t|=210$.
The elements of $\mathcal B_0$ are equidistributed modulo $7$, and
$b,b+k$ agree modulo $7$ but have opposite parity. For type~$1$ both
indices are even multiples of $7$. Thus
\[
 |S_0\cap(r+14\Z)|=15\quad(r=0,\ldots,13),\qquad S_1\subset14\Z.
\]

Set $D=2k$ and $\beta=\alpha/(4kD)$. For each $n\in S_t$ choose the
cell $[c,c+1)/D$ by
\[
 0\le c<D,\qquad c\equiv a(n)\pmod 2,\qquad
 c\equiv tn\pmod k,\qquad a(n)=\one_{4\Z}(n).
\]
For a pair $n,n'$ with cell indices $c,c'$, we have
$n\equiv n'\pmod k$ and $a(n)+a(n')=1$, so $|c-c'|=k$.
We shift both cells up by $\beta b$.

For $n=N$ we have $b=c=0$. Measuring heights in units of $1/D$,
we move $[0,\alpha)$ up by $k+1$. Thus the vertical sections are
\begin{equation}\label{cells}
 D V_{t,n}=
 \begin{cases}
 D\beta b+[c,c+1),& n\ne N,\\
 {[\alpha,1)\,\cup\,[k+1,k+1+\alpha)},& n=N.
 \end{cases}
\end{equation}

The tile is
\begin{equation}\label{tile}
 \Omega_\star=\bigcup_{t=0}^1\ \bigcup_{n\in S_t}
               (n+I_t)\times V_{t,n}.
\end{equation}
In particular,
\[
 |V_{t,n}|=\frac1D,\qquad
 |\Omega_\star|=\frac{\alpha|S_0|+(1-\alpha)|S_1|}{D}
              =\frac{210}{D}=\frac1{105}.
\]
All vertices lie in $\Q(\sqrt2)^2$. The cut adds one rectangle,
but the two columns at $n=0$ have the same vertical section
$[k,k+1)/D$ and merge into one rectangle. This gives $420$
rectangles in all.

In a fully periodic tiling, every vertical period $(0,h)$ satisfies
$Dh\in14\Z$ (Section~\ref{sec:count}). Since $[k]_{14}=7$ and
$[k+1]_{14}=8$, this rules out both corner gaps $k/D$ and $(k+1)/D$
in Section~\ref{sec:cut} as lengths of vertical periods.

\subsection{Two families of translates}\label{sec:translation}

We translate the entire tile by vectors with integer first coordinate
$h$. Each column of type $t$ and index $n$ thus lies in the strip
$(m+I_t)\times\R$ with $m=n+h$. The first family fills each of its
strips with a single pair of columns. The second fills the remaining
strips one unit of height at a time, in the scale of~\eqref{cells}.

Put $J=\Z_k\simeq\Z_9\times\Z_{25}\times\Z_{49}$ and identify
$\Z_{4k}$ with $\Z_4\times J$ via
\[
 \pi_k(n)=([n]_4,[n]_k),\qquad
 \pi_k(n(b,d))=(d,[b]_k).
\]
Indeed, $4\mid b$ and $k\equiv1\pmod4$. For each type,
$[b]_k$ specifies the pair and $d$ the column.

In $\Z_{p^2}$ put $L_p=\{0,\ldots,p-1\}$ and $H_p=p\Z_{p^2}$,
so that $\Z_{p^2}=L_p\oplus H_p$. By Table~\ref{tab:types},
$\pi_k$ maps $S_t$ bijectively onto $A_t$, where
\[
 \begin{aligned}
 F_0&=H_3\times H_5\times L_7,& A_0&=L_2\times F_0,\\
 F_1&=L_3\times L_5\times H_7,& A_1&=H_2\times F_1 .
 \end{aligned}
\]

For the first family, $h\in k\Z$ and hence $[m]_k=[n]_k\in F_t$.
To fill the remaining strips for both types simultaneously, we use
a single list $\mathcal D$ of triples. With $h,q\in\Z$, set
\begin{equation}\label{centers}
 \begin{aligned}
 \Lambda_0&=k\Z\times\tfrac{2}{D}\Z,\\
 \Lambda_1&=\{(h,\beta h+q/D):
       ([h]_4,[q]_k,[q-h]_k)\in\mathcal D\}.
 \end{aligned}
\end{equation}
The triple $(\xi,w_0,w_1)$ in~\eqref{centers} gives
\[
 \pi_k(h)=(\xi,w_0-w_1),\qquad [q-th]_k=w_t\quad(t=0,1).
\]

\begin{lemma}[Two partitions]\label{lem:tables}
There exists a finite list $\mathcal D$ of triples
$(\xi,w_0,w_1)\in\Z_4\times J^2$ with the following properties.
For $t=0,1$ enter $g=(\xi,w_0-w_1)$ in row $w_t$ of a table
$\mathcal T_t$. Writing $\mathcal T_t(w)$ for the list in row $w$, we have
\[
 \bigsqcup_{g\in\mathcal T_t(w)}(A_t+g)
       =\Z_4\times(J\setminus F_t)\qquad(w\in J).
\]
For fixed $t$ and $z$ on the right, write $z=u_w+g_w$ with
$u_w\in A_t$ and $g_w\in\mathcal T_t(w)$. The first coordinate $d$
of $u_w$ is independent of $w$.
\end{lemma}

The construction is given in Appendix~\ref{app:tables}. For
$[m]_k\notin F_t$, each row selects a unique column via
$\pi_k(m)=\pi_k(n)+\pi_k(h)$. Since $A_t+g$ misses $\Z_4\times F_t$,
we have $[h]_k=w_0-w_1\ne0$ for every center in $\Lambda_1$.
Hence $\Lambda_0\cap\Lambda_1=\varnothing$.

\subsection{Verification of the tiling}\label{sec:verify}

Fix a strip $(m+I_t)\times\R$. A column of index $n$ contributes
only for $h=m-n$. In units of $1/D$, the vertical shifts in
\eqref{centers} repeat modulo $2$ and $k$, respectively. It therefore
suffices to check the covering on the two circles.

By~\eqref{cells}, $DV_{t,n}$ projects bijectively onto a unit interval
on each circle, with respective starting points
\[
 D\beta b+a(n)\pmod 2,\qquad D\beta(n-dk)+tn\pmod k.
\]
For $n\ne N$ this follows from the choice of $c$. For $n=N$,
$[k+1]_2=0$ and $[k+1]_k=1$, so the two pieces reassemble as
\[
 \begin{aligned}
 {}[\alpha,1)\sqcup[0,\alpha)&=[0,1) &&\text{modulo }2,\\
 {}[\alpha,1)\sqcup[1,1+\alpha)&=[\alpha,1+\alpha) &&\text{modulo }k.
 \end{aligned}
\]
Here $D\beta(N-2k)=\alpha$.

Suppose first that $[m]_k\in F_t$. By Lemma~\ref{lem:tables}, only
$\Lambda_0$ contributes. The condition $k\mid m-n$ selects one
pair, whose starting points $D\beta b$ and $D\beta b+1$ give a
partition of the circle of length $2$.

Now suppose that $[m]_k\notin F_t$. Only $\Lambda_1$ contributes.
For each $w\in J$, Lemma~\ref{lem:tables} gives a unique triple
with $w_t=w$ and a unique column $n$. Although $n$ may depend on $w$,
$d$ does not. Since $n+h=m$ and $[q-th]_k=w$, the starting point is
\[
 D\beta(n-dk)+tn+D\beta h+q
 \equiv \underbrace{D\beta(m-dk)+tm}_{\text{fixed in the strip}}+w
 \pmod k.
\]
As $w$ runs through $J$, the intervals therefore partition the circle
of length $k$. In both cases all lifts of the intervals are present
by~\eqref{centers}, so each height is covered exactly once.

We conclude that $\Omega_\star$ tiles the plane with tiling set
$\Lambda_0\sqcup\Lambda_1$. Note that adding $D$ to $q$ or $4k$ to
$h$ preserves the conditions in~\eqref{centers}. Thus the two sets
of centers are finite unions of cosets of the respective lattices
\[
 \mathcal L_0=\Z(0,1)+\Z(4k,0),\qquad
 \mathcal L_1=\Z(0,1)+\Z(4k,4k\beta).
\]
In particular, both families have the vertical period $(0,1)$.

\section{No fully periodic tiling}\label{sec:obstruction}

Let $\Lambda$ be any tiling set for $\Omega_\star$. Suppose for a
contradiction that $\mathcal L\subset\Per(\Lambda)$ is a full-rank
lattice. Since sufficiently close translates overlap in positive area,
$\Lambda$ is uniformly separated and hence finite modulo $\mathcal L$.

In fact, the multiplicity
$M(z)=\sum_{\lambda\in\Lambda}\one_{\Omega_\star}(z-\lambda)$ is $1$
everywhere. By local finiteness and the half-open convention, $M$ is
constant on $z+[0,\varepsilon)^2$ for some $\varepsilon>0$ depending
on $z$. Since $M=1$ almost everywhere, $M(z)=1$.

A full-rank lattice need not contain a nonzero vertical vector.
Counting endpoints restricts the length of any vertical period,
should one exist. Counting corners then forces a vertical period of
irrational length.

We identify multisets with their multiplicity functions and write
$\tau_u$ for translation, $\sqcup$ for addition of multiplicities and
$+$ for the multiset of pairwise sums. In both counts we use
Lemma~\ref{lem:split} of Appendix~\ref{app:split} to separate shifts
according to the relation $u\sim v$ if $u-v$ has finite order.

\subsection{Counting endpoints}\label{sec:count}

\begin{proposition}\label{prop:endpoints}
For any fully periodic tiling by $\Omega_\star$ and any vertical
period $(0,h)$ of this tiling, one has $Dh\in14\Z$.
\end{proposition}

\begin{proof}
Let $(0,h)\in\Per(\Lambda)$ with $h>0$, and let $X$ be the
multiset of first coordinates of $\Lambda\cap(\R\times[0,h))$.
Each vertical orbit meeting the line at $x$ contributes $1/D$,
so for every $x\in\R$,
\[
 Dh=D\int_0^h M(x,y)\,dy
    =\sum_{t=0}^1\sum_{u\in X+S_t}\one_{I_t}(x-u).
\]
In particular, $C:=Dh$ is an integer (cf.~\cite{KL}).

Choose $(s,y)\in\mathcal L$ with $s>0$. This period permutes the
vertical orbits, so $X+s=X$. Integrating over $[0,s)$ gives
\[
 Cs=|X\cap[0,s)|\sum_{t=0}^1|S_t|\,|I_t|
   =210|X\cap[0,s)|.
\]
Thus $s\in\Q$. Choose $q\in14\Z_{>0}$ with $q/s\in\Z$ and work
on $\R/q\Z$, writing $X$ for the multiset represented by $X\cap[0,q)$.

Let $U_t=X+S_t$. Since the covering multiplicity is constant, at each
point the number of intervals beginning there equals the number ending
there (cf.~\cite[Corollary~2.1]{LL}). Thus
\[
 U_0\sqcup\tau_\alpha U_1=\tau_\alpha U_0\sqcup\tau_1 U_1 .
\]
The shifts of $X$ in $\Z$ and in $\alpha+\Z$ belong to distinct
classes since $\alpha$ is irrational. Separating them by
Lemma~\ref{lem:split} gives
\[
 U_0=\tau_1U_1,\qquad \tau_\alpha U_1=\tau_\alpha U_0,
 \qquad\text{hence}\qquad U_0=U_1=\tau_1U_1.
\]

Let $B=\lfloor X\rfloor$ in $\Z_q$, with multiplicities.
Since rounding down commutes with integer translations, $S_t+B$
is $1$-periodic with $210|B|=Cq$ entries. Thus every residue occurs
$C$ times. As $S_1\subset14\Z$, for each $r\in\Z_{14}$ we have
\[
 210\,\#\{b\in B:b\equiv r\pmod{14}\}
   =\#\{u\in S_1+B:u\equiv r\pmod{14}\}=\frac{Cq}{14}.
\]

Now sum the entries of $S_0+B$ in the class $r$ modulo $14$.
By the uniformity of $B$ and $S_0$ modulo $14$, respectively,
\[
 T_r:=\sum_{\substack{n\in S_0,\ b\in B\\ n+b\equiv r\pmod{14}}}(n+b)
   =\frac{|B|}{14}\sum_{n\in S_0}n+15\sum_{b\in B}b
   \quad\text{in }\Z_q.
\]
In particular $T_0=T_1$. But adding $1$ carries the $Cq/14$ entries
in class $0$ to those in class $1$, with multiplicities. Hence
\[
 0\equiv T_1-T_0\equiv\frac{Cq}{14}\pmod q,
 \qquad\text{so}\qquad 14\mid C.
\]
\end{proof}

\subsection{Counting corners}\label{sec:cut}

\begin{proposition}\label{prop:corners}
In any fully periodic tiling by $\Omega_\star$ there exists a
vertical period of irrational length.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:endpoints}, neither $k/D$ nor $(k+1)/D$
can be the length of a vertical period. We assign weights to isolate
the corresponding pairs of corners in Figure~\ref{fig:last}.

\begin{figure}[htbp]
\centering
\small
\begin{minipage}[c]{.51\linewidth}
 \centering
 \begin{tikzpicture}[x=1bp,y=1bp,inner sep=0pt,outer sep=0pt,
     piece/.style={draw=ink,fill=ink!7,line width=.5bp}]
  \draw[piece] (0,0) rectangle (66,17);
  \draw[piece] (0,49) rectangle (66,73);
  \newcommand{\cornerlevel}[4]{%
    \fill[ink] (0,#1) circle (1.55bp) (66,#1) circle (1.55bp);
    \node at (-11,#1) {$#2$};
    \node at (77,#1) {$#3$};
    \draw[ink!38,line width=.35bp] (86,#1) -- (99,#1);
    \node[anchor=west] at (105,#1) {$#4$};}
  \cornerlevel{73}{-}{+}{(k+1)/D+4k\beta}
  \cornerlevel{49}{+}{-}{(k+1)/D}
  \cornerlevel{17}{-}{+}{1/D}
  \cornerlevel{0}{+}{-}{4k\beta}
 \end{tikzpicture}
\end{minipage}\hspace{.045\linewidth}%
\begin{minipage}[c]{.42\linewidth}
 \centering\small\tablerules
 \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}\hspace{.55em}}lcc@{\hspace{.55em}}}
  \toprule
  Pair & $j$ & Vertical gap\\
  \midrule
  Inner & $0$ & $k/D$\\
  Outer & $4k$ & $(k+1)/D$\\
  \bottomrule
 \end{tabular*}
\end{minipage}
\caption{Corner signs, heights and vertical gaps in column $N$ (not to scale).}
\label{fig:last}
\end{figure}

Keep the two rectangles at $n=0$ separate and put $w=1-\alpha$.
Each corner has the form
\[
 u=(i-\epsilon w,j\beta+r),\qquad
 i,j\in\Z,\quad i\le N+1,\quad 0\le j\le4k,\quad
 \epsilon\in\{0,1\},\quad r\in\Q.
\]
For $n\ne N$ we have $i<N+1$ and $j=b<4k$. In column $N$,
$i=N+1$ and $\epsilon$ is $1$ on the left and $0$ on the right.
The inner and outer corners have $j=0$ and $j=4k$, respectively
(Figure~\ref{fig:last}).

Enumerate the corners $u_\ell$ with multiplicity, assigning sign
$\sigma_\ell=+1$ at the lower left and upper right and $-1$ elsewhere.
Write $\bar\Lambda$ for the image of $\Lambda$ in $\R^2/\mathcal L$.
The alternating sum of the four quadrant limits of $M$ at each
point is zero. Edges cancel, leaving only the corners
(cf.~\cite[\S2, p.~4]{Ch}), so on $\R^2/\mathcal L$ we have
\[
 \sum_\ell \sigma_\ell\tau_{u_\ell}\bar\Lambda=0.
\]

Suppose that no vertical period has irrational length. Then
$(0,\beta)\notin\Span_{\Q}\mathcal L+(\{0\}\times\Q)$, for otherwise
clearing denominators would give such a period in $\mathcal L$.
On the rational span of $\mathcal L$, $(0,1)$, $(0,\beta)$, $(1,0)$
and $(w,0)$, choose a $\Q$-linear functional $\varphi$ with
\[
 \varphi|_{\mathcal L}=0,\qquad \varphi(0,1)=0,\qquad \varphi(0,\beta)=1.
\]
The weight of $u$ is therefore
\[
 \varphi(u)=i\lambda-\epsilon\omega+j,\qquad
 \lambda=\varphi(1,0),\quad \omega=\varphi(w,0).
\]
Two shifts whose difference has finite order modulo
$\mathcal L$ have the same weight. By Lemma~\ref{lem:split}, the
signed contributions thus cancel separately at each weight.

For fixed $\epsilon$, the bounds on $i,j$ give
\[
 \begin{aligned}
 \lambda\ge0&:\quad \varphi(u)\le (N+1)\lambda-\epsilon\omega+4k,\\
 \lambda<0&:\quad \varphi(u)\ge (N+1)\lambda-\epsilon\omega.
 \end{aligned}
\]
Equality holds precisely at the outer and inner pairs of column $N$,
respectively. Thus the extreme weight selects one or both sides.

Let $h$ be the gap within a selected pair and put
$Y=\bar\Lambda-\tau_{(0,h)}\bar\Lambda$. Since $\Lambda$ is the full
preimage of $\bar\Lambda$ and $(0,h)\notin\Per(\Lambda)$, we have
$Y\ne0$. A single pair contributes a translate of $\pm Y$ and cannot
cancel. The opposite side has reversed signs, so cancellation gives
$Y=\tau_{(w,0)}Y$. Translation by $(w,0)$ permutes the finite nonempty
set $\supp Y$, whence $(mw,0)\in\mathcal L$ for some $m\in\Z_{>0}$.

Take a horizontal line meeting the interior of a type~$0$ rectangle
and avoiding all horizontal edges. If this rectangle starts at $x$,
then $x+mw$ is also a left endpoint. Counting the whole intervals of
each type in $[x,x+mw)$ gives
\[
 mw=m_0\alpha+m_1w,\qquad m_0\ge1,\qquad
 \frac{\alpha}{w}=\frac{m-m_1}{m_0}\in\Q,
\]
a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sharp}}

Section~\ref{sec:tile} gives a tiling by $\Omega_\star$. In any fully
periodic tiling, Proposition~\ref{prop:endpoints} would force every
vertical period to have length in $(14/D)\Z$, contradicting
Proposition~\ref{prop:corners}.\qed

\emph{Two lattices.}
The lattices constructed in Section~\ref{sec:tile} satisfy
$\mathcal L_0\cap\mathcal L_1=\Z(0,1)$, as $4k\beta$ is irrational.
This observation alone leaves open the possibility of a fully
periodic tiling with a different set of centers. For instance, the
union of $18$ rectangles constructed by Chen~\cite[Proposition~10.1]{Ch}
admits both a tiling whose only periods are vertical and a tiling
with center set $3\Z\times\Z$.

If the lattices in~\eqref{eq:cosets} for $\Omega_\star$ were all
commensurable, their intersection $\bigcap_i\mathcal L_i$ would be
a full-rank sublattice of $\Per(\Lambda)$, contrary to Theorem~\ref{thm:sharp}.
Thus two commensurability classes are necessary and, by our construction,
sufficient. For another example of two periodic parts with a common
period, see~\cite[Theorem~5]{Bo}.

\emph{Irrational lengths.}
Since $k-1,k\notin S_1$, the type~$0$ column at $k$ meets no type~$1$
column on either side. The ratio of its width to that of column $N$
is $\alpha/(1-\alpha)=1+\sqrt2$. This ratio of parallel edge lengths
is affine invariant and would be rational for rational endpoints.
Thus~\cite{R} does not apply.

\begin{samepage}
\begin{corollary}\label{cor:noflc}
No tiling by $\Omega_\star$ has FLC.
\end{corollary}
\begin{proof}
Replacing the rectangles by their interiors changes $\Omega_\star$
only on a null set. For this axis-parallel polygonal set, an FLC
tiling would yield a fully periodic one by de Dios Pont
et al.~\cite[Theorem~1.1]{AP}, contrary to Theorem~\ref{thm:sharp}.
\end{proof}
\end{samepage}

\section{A common period}\label{sec:common}

The two families in Section~\ref{sec:tile} have a common vertical
period. For a general tile we decompose the plane into periodic
regions and retile each region with a vertical period $t_i>0$.
The key point is to deduce $t_i/t_j\in\Q$ by comparing vertical
averages.

\subsection{Two propositions}

Let $E$ be a planar tile. Choose a bounded Borel representative
and write $F=\one_E$. For a locally finite set $A$ of centers let
\[
 \delta_A=\sum_{a\in A}\delta_a,\qquad
 (F*\delta_A)(z)=\sum_{a\in A}F(z-a).
\]
We call $F*\delta_A$ the \emph{coverage} of the family. Thus
$A\in\mathcal T(E)$ if and only if $F*\delta_A=1$.
Equalities of functions are understood almost everywhere, and
equalities of measures are exact.

Write $\pi(x,y)=x$, $E_x=\{y:(x,y)\in E\}$ and
$f(x)=|E_x|$. Recall that a set is \emph{relatively dense} if
every ball of some fixed radius meets it.

We first impose finite local complexity on each family separately.

\begin{proposition}[Periodic decomposition]\label{prop:decomposition}
In suitable orthonormal coordinates there exist $T>0$, a finite set
$S\subset\R$ and a tiling set $A$ for $E$ such that
\[
 A=\bigsqcup_{i=1}^m A_i,\qquad \pi(A)\subset S+T\Z.
\]
Each $A_i$ is relatively dense, has FLC and satisfies
\[
 F*\delta_{A_i}=\one_{U_i\times\R},\qquad U_i+T=U_i
\]
for some measurable $U_i\subset\R$.
\end{proposition}

We next retile each region without changing its coverage.

\begin{proposition}[Retiling a periodic region]\label{lem:target}
Let $A\subset\R^2$ be relatively dense with FLC. Suppose that
\[
 \pi(A)\subset S+T\Z,\qquad F*\delta_A=G=\one_{U\times\R},\qquad U+T=U
\]
for some $T>0$, finite $S\subset\R$ and measurable $U\subset\R$.
Then there exists $A'\subset\R^2$ such that
\[
 F*\delta_{A'}=G,\qquad (0,t),(L,s)\in\Per(A')
\]
for some $t>0$, $L\in T\Z_{>0}$ and $s\in\R$.
\end{proposition}

\subsection{Proof of Theorem~\ref{thm:structure}}\label{sec:join}

Apply Proposition~\ref{lem:target} to each $A_i$ in
Proposition~\ref{prop:decomposition}. The resulting sets $A'_i$ satisfy
\[
 F*\delta_{A'_i}=\one_{U_i\times\R},\qquad
 \sum_{i=1}^m F*\delta_{A'_i}=1.
\]
Since $|E|>0$, the $A'_i$ are pairwise disjoint. Taking a common
positive multiple $a$ of the horizontal steps $L_i\in T\Z_{>0}$ gives
periods $(0,t_i)$ and $(a,s_i)$ for $A'_i$. By uniform separation,
\[
 A'_i=\bigsqcup_{(b,c)\in R_i}
 \bigl((b,c)+\Z(0,t_i)+\Z(a,s_i)\bigr)
\]
for some finite set $R_i$ of representatives.

Averaging over a vertical period gives
\[
 \frac{1}{t_i}\int_0^{t_i}\sum_{n\in\Z} F(x-b,y-c-nt_i)\,dy
 =\frac{f(x-b)}{t_i}.
\]
The average is independent of $c$. Summing over the translates by
$(a,s_i)$ thus amounts to periodizing $f$ with period $a$. On
$\R/a\Z$ put
\[
 \mu_i=\frac{1}{t_i}\sum_{(b,c)\in R_i}\delta_b,\qquad
 \bar f(x)=\sum_{n\in\Z} f(x-na).
\]
Summing over $R_i$ and using commutativity of convolution gives
\begin{equation}\label{eq:swap}
 \one_{U_i}=\bar f*\mu_i,\qquad
 \one_{U_i}*\mu_j=\bar f*\mu_i*\mu_j=\one_{U_j}*\mu_i .
\end{equation}
The common convolution $H$ in~\eqref{eq:swap} satisfies
\[
 \int_{\R/a\Z}H=|E|\,\frac{|R_i||R_j|}{t_i t_j}>0,\qquad
 H(x)\in t_j^{-1}\Z\cap t_i^{-1}\Z\quad\text{a.e.}
\]
Hence the intersection contains a nonzero element, so $t_i/t_j\in\Q$.

Choose $t>0$ with $t/t_i\in\Z$ for every $i$. For the periods
$(0,t)$ and $(a,s_i)$ we may take the representatives
\[
 D_i=\{d+(0,kt_i):d\in R_i,\ k\in\Z,\ 0\le k<t/t_i\}.
\]
This yields the representation~\eqref{eq:cosets}, as desired.\qed

\section{A projection of finite local complexity}\label{sec:projection}

The set of centers in~\eqref{centers} fails to have FLC by
Corollary~\ref{cor:noflc}, yet its projection onto the horizontal axis
consists entirely of integers. As a first step towards
Proposition~\ref{prop:decomposition}, we show that a weaker form of this
last assertion holds for every planar tile.

\begin{proposition}\label{prop:flc}
Every planar tile admits a tiling for which the orthogonal projection of
the set of centers onto some line has finite local complexity.
\end{proposition}

For $S\subset\R$ or $S\subset\R^2$, write
$D_R(S)=(S-S)\cap\overline B(0,R)$.
We seek a tiling set $A$ and coordinates in which $B=\pi(A)$ satisfies
$\#D_R(B)<\infty$ for every $R>0$.

The main difficulty is that two centers with nearby first coordinates
may be arbitrarily far apart vertically. We first remove certain
periodic columns and control the horizontal differences between nearby
centers. A period then allows us to drop the restriction on the heights.
Finally, we recover the missing first coordinates by vertical averaging.

\subsection{Finding a splitting}\label{sec:strips}
A \emph{splitting} of $A$ along a line $L$ through the origin is a
partition $A=A_1\sqcup A_2$ into nonempty sets such that
\[
 (F*\delta_{A_i})(\,\cdot+u)=F*\delta_{A_i}
 \qquad (u\in L,\ i=1,2).
\]
In particular, $(A_1+u)\sqcup A_2$ is a tiling set for $E$ for every $u\in L$.

We write $A_n\to A$ if $\delta_{A_n}\to\delta_A$ vaguely. Recall that
$\mathcal T(E)$ is compact in this topology~\cite[\S3]{Ch}. Indeed,
$|E\cap(E+v)|\to |E|>0$ as $v\to0$, and $E$ is bounded. Thus all
tilings have a common separation bound and a common covering radius.
A diagonal argument gives a convergent subsequence. On any ball whose
boundary misses the limit set $A$, the centers eventually match those
of $A$ with errors tending to zero. By continuity of translations in
$L^1$, we have $F*\delta_{A_n}\to F*\delta_A$ in $L^1_{\mathrm{loc}}$,
so $F*\delta_A=1$. The argument also applies to finitely colored centers.

We refer to the closure of the translation orbit of a set or measure as
its \emph{hull}. Every nonempty compact system contains a \emph{minimal}
subsystem, that is, one in which every orbit is dense. In a minimal
system the translates of any nonempty open set cover the system, and by
compactness finitely many of them suffice. In particular, the return
times to this open set are relatively dense. We will also use the fact
that the image of a minimal system under a continuous map commuting with
translations is minimal.

\begin{samepage}
\begin{lemma}[Limiting displacements]\label{lem:move}
Suppose that $A_n\to A$ in $\mathcal T(E)$. Write $a+h_a(n)\in A_n$
for the center corresponding to $a\in A$ for large $n$, where $h_a(n)\to0$.
Pass to a diagonal subsequence on which each pair of displacements
is either eventually equal or eventually distinct. Let $C_j$ be the
classes of the relation
\[
 a\sim b\quad\Longleftrightarrow\quad h_a(n)=h_b(n)
 \quad\text{for all sufficiently large }n,
\]
and put $F_j=F*\delta_{C_j}$. If there is more than one class, there
exists a line $L$ through the origin such that
\begin{itemize}
\item[(i)] $F_j(\,\cdot+u)=F_j$ for every $j$ and $u\in L$.
\item[(ii)] For every finite $S\subset A$ there is an $n_S$ such that
$h_a(n)-h_b(n)\in L$ for all $a,b\in S$ and $n\ge n_S$.
\end{itemize}
\end{lemma}
\end{samepage}

We defer the proof to Appendix~\ref{app:move}.

Fix $A$ in a nonempty minimal translation system $X\subset\mathcal T(E)$.
Write $\tau_u g(x)=g(x-u)$, $\tau_u\delta_x=\delta_{x+u}$ and
$\Delta_u=I-\tau_u$.

Suppose first that $A$ has FLC. We use Lemma~\ref{lem:diff} below,
whose proof is independent of the splitting argument. For any $v\ne0$,
the measure $M=\Delta_v\delta_A$ has bounded integer weights and
support in the FLC set $A\cup(A+v)$. Since $F*M=\Delta_v1=0$,
part~(i) gives a product of differences annihilating $M$ if $M\ne0$.
Appending $\Delta_v$ gives a product annihilating $\delta_A$.
If $M=0$, the single factor $\Delta_v$ suffices.

Apply Lemma~\ref{lem:diff}(ii) to $\delta_A$, whose hull is minimal.
If $A$ has a nonzero period $u$, project onto $u^\perp$. Two projected
points at distance at most $R$ have lifts in $A$ at distance at most
$R+|u|$, since we may add an integer multiple of $u$ to one lift.
Thus the projection has FLC. In the other case, finitely many translates
of a full-rank lattice cover $A$. Projecting perpendicular to one basis
vector maps this lattice onto a one-dimensional lattice. The image of
$A$ therefore lies in finitely many cosets of the latter and has FLC.

Suppose now that $A$ fails to have FLC. Choose $a_n,b_n\in A$ with
the differences $d_n=b_n-a_n$ bounded and pairwise distinct.
Passing to a subsequence, we have
\[
 A-a_n\to A_\infty\in X,\qquad d_n\to d,\qquad 0,d\in A_\infty.
\]
Uniform separation gives $d\ne0$. Since $h_0(n)=0$ and
$h_d(n)=d_n-d\ne0$ eventually, Lemma~\ref{lem:move}(i) yields a
splitting of $A_\infty$.

\begin{corollary}[Differences between centers]\label{cor:attain}
For $R>0$, the set $K_R=\bigcup_{A\in\mathcal T(E)}D_R(A)$ is contained
in finitely many affine lines and meets each line through the origin
in only finitely many points.
Furthermore, only finitely many directions admit a splitting.
\end{corollary}
\begin{proof}
For distinct $d_n\in K_R$, choose $A_n\in\mathcal T(E)$ with
$0,d_n\in A_n$. As above, after passage to a subsequence,
$A_n\to A$ and $d_n\to d\in A\setminus\{0\}$, so $K_R$ is compact.
By Lemma~\ref{lem:move}(ii), $d_n-d=h_d(n)-h_0(n)\in L$ for all
sufficiently large $n$. Thus near any $d\in K_R$ finitely many lines
through $d$ cover $K_R$.
Otherwise we could choose $d_n\to d$ with the $d_n-d$ pairwise
nonparallel. Compactness now gives the first assertion.

Suppose now that all the $d_n$ lie on a line through the origin. The
direction of invariance in the lemma must then be that of this line.
Since the line also contains $d$, the translates $E$ and $E+d$ have
sections of positive length on precisely the same family of lines
parallel to it. This family has positive transverse measure. By part~(i)
of the lemma each of two distinct classes would thus cover almost every
such line up to a null set, a contradiction.

Finally, let $r$ be a common covering radius. Join centers in opposite
parts of a splitting by a segment, subdivide it at intervals of length
at most one, and take a nearest center at each subdivision point.
Two successive centers $a,b$ belong to opposite parts. Sliding one part
in the unit direction $u$ of the splitting gives
\[
 |a-b|\le 2r+1,\qquad a-b+[-1,1]u\subset K_{2r+2}.
\]
The finitely many lines covering $K_{2r+2}$ allow only finitely many
such directions.
\end{proof}

\subsection{The projection graph}

Take the splitting direction to be vertical. To see which columns
must move together, put $B=\pi(A)$ and $P=\{x:f(x)>0\}$.
For $b\in B$, call $A\cap(\{b\}\times\R)$ the \emph{column} at $b$.
Join distinct vertices $b,b'\in B$ if $|(P+b)\cap(P+b')|>0$.
For each connected component $C$, put
\[
 A_C=A\cap(C\times\R),\qquad U_C=P+C=\bigcup_{b\in C}(P+b).
\]
By countability the $U_C$ are pairwise disjoint up to null sets.
Fubini's theorem and $F*\delta_A=1$ therefore give
$F*\delta_{A_C}=\one_{U_C\times\R}$.

Conversely, suppose $G=F*\delta_{A'}$ is vertically invariant for some
$A'\subset A$. Then $\partial_yG=0$ in distributions, so $G$ is
constant almost everywhere on almost every vertical line. For
$b\in\pi(A')$, a tile centered over $b$ has sections of positive
length over $P+b$. Hence $G=1$ on $(P+b)\times\R$. This forces
$A'$ to contain the entire column at $b$ and every neighboring column.
Each part of a vertical splitting is therefore a union of sets $A_C$.

Since $|P\cap(P+u)|\to|P|>0$ as $u\to0$, distinct components are
separated by some $\rho>0$. We call a singleton component an
\emph{isolated column}.

\begin{lemma}\label{lem:local}
If $A$ admits a vertical splitting, then $B$ is locally finite and
\[
 D_R^*(B)=\bigcup_{C\ne C'}\bigl((C-C')\cap[-R,R]\bigr)
\]
is finite for every $R>0$, where $C,C'$ range over the components.
\end{lemma}
\begin{proof}
For $d\in D_R^*(B)$, sliding one component vertically gives
$\{d\}\times[-1,1]\subset K_{\sqrt{R^2+1}}$. By
Corollary~\ref{cor:attain} only finitely many vertical lines contain
such segments. Fix $b_1,b_2$ in distinct components. Each $b\in B$
lies outside at least one of these components, so
\[
 B\cap[-R,R]\subset\{b_1,b_2\}+D_{R+\max(|b_1|,|b_2|)}^*(B).
\]
\end{proof}

\subsection{Isolated columns}\label{sec:isolated}

We will use the following uniqueness observation on the line
(cf.~\cite[Lemma~5.1]{Ch}). Let $0\ne g\in L^1_c(\R)$ and let
$\eta$ be a point measure with complex weights and locally finite
support such that $g*\eta=0$.
If $\eta$ vanishes on an interval longer than the diameter of the
essential support of $g$, then $\eta=0$. Indeed, let $z$ be the first
atom to the right of the interval, if one exists, and let $a$ be the
left endpoint of the essential support of $g$. Atoms to the left of
the interval contribute nothing beyond $z+a$. By local finiteness,
on some interval $(z+a,z+a+\varepsilon)$ only the atom at $z$ can
contribute. Its contribution is nonzero on a set of positive measure,
a contradiction. Reflection excludes atoms on the left as well.

\begin{samepage}
\begin{lemma}[One-sided components]\label{lem:one-sided}
Any component bounded above or below consists of an isolated column. The
isolated columns in all tilings by $E$ have a common positive vertical
period. If there is at least one isolated column, then $f=c_E\one_P$ for
some $c_E>0$. Furthermore, the number of nonsingleton components is
uniformly bounded.
\end{lemma}
\end{samepage}
\begin{proof}
Let $C$ be a component bounded on one side. As $B$ is unbounded in both
directions, this component induces a splitting. By Lemma~\ref{lem:local},
after reflecting if necessary and applying translations, we may assume
that $\min C=\operatorname*{ess\,inf}P=0$. By local finiteness, all other columns
in $C$ lie at least $\eta>0$ to the right of column zero.

For almost every $x\in P\cap(0,\eta)$, column zero alone tiles
the vertical line at $x$. Fix such an $x$ and write
$Z=\{z:(0,z)\in A\}=\{z_j:j\in\Z\}$, with $z_j<z_{j+1}$. Then
\[
 \one_{E_x}*\delta_Z=1,\qquad \gamma_j:=z_{j+1}-z_j\le\diam E,\qquad
 (0,\gamma_j)\in K_{\diam E}.
\]
By Corollary~\ref{cor:attain} the gaps belong to a fixed finite set.
Choose $\ell$ so that every $\ell$ consecutive gaps sum to more than
$\diam E$, and let $r$ bound the number of possible $\ell$-blocks.
For some $0\le i<j\le r$,
\[
 (\gamma_i,\ldots,\gamma_{i+\ell-1})
   =(\gamma_j,\ldots,\gamma_{j+\ell-1}).
\]
Thus $Z-z_i$ and $Z-z_j$ agree on $[0,z_{i+\ell}-z_i]$. Applying
the uniqueness observation with $g=\one_{E_x}$ to the difference of
their counting measures, we obtain the period $t=z_j-z_i$ of $Z$.
As a sum of at most $r$ gaps, $t$ has only finitely many possible values.

We now use this period to show that column zero in fact fills its entire
strip (cf.~\cite[Lemma~8.2]{Ch}). For $0\ne\xi\in t^{-1}\Z$, let
\[
 g_\xi(x)=\int F(x,y)e^{-2\pi i\xi y}\,dy,\qquad
 a_\xi=\frac1t\sum_{z\in Z\cap[0,t)}e^{-2\pi i\xi z}.
\]
The corresponding Fourier coefficient of the coverage of column
zero is $a_\xi g_\xi(x)$. If $g_\xi$ is not identically zero, let $s$ be the left endpoint of its essential support. For $x\in(s,s+\eta)$ and $b\in C\setminus\{0\}$
we have $x-b<s$. Thus by countability we may choose $x$ in this
interval outside all exceptional null sets with
\[
 g_\xi(x)\ne0,\qquad g_\xi(x-b)=0\quad(b\in C\setminus\{0\}).
\]
Since $F*\delta_{A_C}$ is independent of height,
\[
 0=\frac1{nt}\int_0^{nt}(F*\delta_{A_C})(x,y)e^{-2\pi i\xi y}\,dy
   =a_\xi g_\xi(x)+O(1/n).
\]
Indeed, every complete section from another column contributes zero,
and by uniform separation only $O(1)$ sections straddle the endpoints.
Letting $n\to\infty$ gives $a_\xi=0$.

Thus all nonzero Fourier modes of column zero vanish. Its coverage
is binary and positive over $P$, so, with $m=|Z\cap[0,t)|$,
\[
 \one_P(x)=\sum_{z\in Z}F(x,y-z)
   =\frac1t\int_0^t\sum_{z\in Z}F(x,u-z)\,du
   =\frac mt f(x).
\]
This leaves no room for a neighbor. Also $f=c_E\one_P$, where
$c_E=t/m$ depends only on $E$. The finitely many possible periods
$t\in c_E\Z$ therefore admit a common multiple.

Finally, every nonsingleton component is unbounded in both directions and
hence meets a fixed bounded interval, since each edge has length at most
$\diam P$. The separation by $\rho$ now bounds the number of such
components.
\end{proof}

\begin{corollary}\label{cor:double}
If there are two components unbounded in both directions, then $B$ has
FLC.
\end{corollary}
\begin{proof}
Let $b,c$ belong to the same component, with $|b-c|\le R$. A different
component unbounded in both directions contains a point $d$ with
$|b-d|\le\diam P$, since each edge has length at most $\diam P$.
In the notation of Lemma~\ref{lem:local},
\[
 b-c=(b-d)-(c-d)\in D_{\diam P}^*(B)-D_{R+\diam P}^*(B).
\]
This is a finite set, and the lemma covers pairs in distinct components.
\end{proof}

If some splitting in $X$ has two components unbounded in both directions,
then by Corollary~\ref{cor:double} we already have the desired
projection. We may thus assume that every splitting in $X$ has at most
one nonsingleton component, in view of Lemma~\ref{lem:one-sided}. We will
need to compare the periods of isolated columns in different directions.

\begin{lemma}[Projected periods]\label{lem:steps}
Suppose that there is a vertical isolated column and an isolated column
in some other direction $w$, possibly in different tilings. Then for any
nonzero period vector $p_w$ of the latter column one has
$|\pi(p_w)|/|P|\in\Q$.
\end{lemma}
\begin{proof}
A vertical shear preserves $f$ and makes $w$ horizontal. The second
column then covers $\R\times Q$ for some bounded set $Q$ of positive
length. Let $S$ be the set of first coordinates of its centers.
Integrating vertically and using $f=c_E\one_P$ from
Lemma~\ref{lem:one-sided} gives
\[
 \sum_{s\in S}\one_P(x-s)=\frac{|Q|}{c_E}=:N\in\Z_{>0}.
\]
Put $T=|\pi(p_w)|$ and $m=|S\cap[0,T)|$. Integrating over $[0,T)$
gives $NT=m|P|$, whence $T/|P|=m/N\in\Q$.
\end{proof}

\subsection{Removing isolated columns}\label{sec:differences}

By the discussion above, the splitting directions in $X$ form a nonempty
finite set $\mathcal V$ (see Section~\ref{sec:strips} and
Corollary~\ref{cor:attain}). Since every splitting has at least two
components and at most one of them is a nonsingleton, there is always an
isolated column. For each $w\in\mathcal V$, let $p_w\ne0$ be a common
period of all isolated columns in the direction $w$, as provided by
Lemma~\ref{lem:one-sided}.

We fix a direction $v\in\mathcal V$ and take it to be vertical. Starting
with a tiling in $X$ which splits along $v$, we choose $A$ in a minimal
subsystem of its vertical hull. By periodicity, an isolated column
persists in the limit, and by local convergence the remaining columns
still cover the same region. Hence $A$ splits vertically, and $B=\pi(A)$
is locally finite by Lemma~\ref{lem:local}.

Each $\Delta_{p_w}$ removes the isolated columns in direction $w$.
The last difference $\Delta_{p_v}$ also annihilates
the vertical mean, so we retain both measures
\[
 M_0=\Bigl(\prod_{w\in\mathcal V\setminus\{v\}}\Delta_{p_w}\Bigr)\delta_A,
 \qquad M=\Delta_{p_v}M_0.
\]
Put $Y_0=\supp M_0$ and $B_0=\pi(Y_0)$. We claim that for every $R>0$,
\[
 \#D_R(\supp M)<\infty,\qquad \#\pi\bigl(D_R(Y_0)\bigr)<\infty.
\]
In both assertions the distance is measured in the plane.

Suppose one assertion fails. Let $Q=\sum_{s\in S}c_s\tau_s$ be the
corresponding difference operator, so $Q\delta_A=M$ or $M_0$.
Choose $x_n,y_n\in\supp(Q\delta_A)$ with $|x_n-y_n|\le R$ and pairwise
distinct differences $y_n-x_n$ in the first case, or pairwise distinct
$\pi(y_n-x_n)$ in the second. Passing to a subsequence, we may assume
$A_n=A-x_n\to A_\infty\in X$.

Let $W$ be a bounded window containing all the translated pairs, and let
$W'$ be a ball containing $W-S+B(0,1)$ whose boundary is disjoint from
$A_\infty$. The centers in $W'$ eventually match with errors less than
one. Passing to a further subsequence as in Lemma~\ref{lem:move}, we see
that for all sufficiently large $n$ the centers of each class $C_j$ in
$W'$ have a common displacement $e_{j,n}$. Our choice of the ball ensures
that every center contributing on $W$ is accounted for in this matching.
Thus on $W$ we have
\[
 Q\delta_{A_n}=\sum_{j:\,C_j\cap W'\ne\varnothing}
                     \tau_{e_{j,n}}Q\delta_{C_j}.
\]
Put $T=(A_\infty\cap W')+S$. Then
$y_n-x_n\in T-T+e_{j,n}-e_{k,n}$ for some contributing classes
$C_j,C_k$. Since $T$ is finite, we need only consider $j\ne k$.
By Lemma~\ref{lem:move}(i), the classes are unions of whole components
in a common direction $w\in\mathcal V$.
If $\Delta_{p_w}$ divides $Q$, every isolated column contributes zero.
There is at most one nonsingleton component, so only one class can
contribute.

The remaining case is $Q\delta_A=M_0$ and $w=v$.
Lemma~\ref{lem:move}(ii) applied to $A_\infty\cap W'$ gives
$\pi(e_{j,n}-e_{k,n})=0$ eventually. Thus $\pi(y_n-x_n)\in\pi(T-T)$,
again a contradiction.

\subsection{Comparing points at arbitrary heights}

We know that $\pi(D_R(Y_0))$ is finite for every $R>0$. To prove that
$D_R(B_0)=D_R(\pi(Y_0))$ is finite, we shall find a relatively dense
periodic set near $Y_0$. We use part~(i) of the following lemma here
and both parts in the FLC case of Section~\ref{sec:strips} and in
Section~\ref{sec:retile}. The proof follows Chen~\cite[\S\S2--3]{Ch}.

\begin{samepage}
\begin{lemma}[Difference products]\label{lem:diff}
Let $M$ be a nonzero point measure with bounded integer weights, and
suppose that $D=\supp M$ has FLC.
\begin{itemize}
\item[(i)] If $F*M=0$, then there exists a nonzero finitely supported
integer measure $H$ such that $H*M=0$. In particular, one can find
nonzero vectors $u_i$ such that
\begin{equation}\label{eq:product}
 \Delta_{u_1}\cdots\Delta_{u_k}M=0.
\end{equation}
\item[(ii)] Suppose that~\eqref{eq:product} holds with all $u_i\ne0$, and
that the hull of $M$ is minimal. Then either $M$ has a nonzero period or
$D$ is contained in finitely many cosets of a single full-rank lattice.
In the latter case one may choose a shortest product whose steps lie in
this lattice and are pairwise nonparallel.
\end{itemize}
\end{lemma}
\end{samepage}
\begin{proof}
\emph{(i) From coverage to a finite sum.}
Our first task is to replace $F$ in the identity $F*M=0$ by a finite sum
of point masses. Write $F_a=\tau_a F$ and $m_b=M(\{b\})$. At each covered
point we assign equal weight to the translates containing that point.
More precisely, for $a,b\in D$, let
\[
 U_{ab}=\frac{F_aF_b}{\sum_{c\in D}F_c}\quad(0/0=0).
 \qquad\text{Then}\qquad
 \sum_b m_b U_{ab}=0,\qquad \sum_a U_{ab}=F_b .
\]
To obtain the first identity we multiply $F*M=0$ by $F_a/\sum_c F_c$. The
second follows on summing the shares of the tile at $b$. Since only
centers within distance $\diam E$ of $a$ enter into the definition of
$U_{ab}$, we see from FLC that there are only finitely many distinct
functions $\tau_{-a}U_{ab}$.

We now transfer these identities to point measures,
following~\cite[Proposition~2.1]{Ch}. The convolution ring $R=\Q[\R^2]$
of finite rational linear combinations of point masses is an integral
domain, and the space $L^1_c(\R^2)$ of compactly supported integrable
functions is a torsion-free $R$-module. Both assertions follow from the
analyticity of the Fourier transforms. In particular, $L^1_c$ embeds in
$K\otimes_R L^1_c$, where $K$ is the fraction field of $R$.

Choose a $K$-linear functional which does not vanish on $F$. We clear
denominators simultaneously in its values on $F$ and on the finite list
of functions above, including the denominators of the rational
coefficients. The resulting map commutes with translations, since
$\tau_a$ acts by $\delta_a\in R$. It thus maps $F$ to a nonzero integer
point sum $H$ and each $U_{ab}$ to an integer point sum $V_{ab}$. We
conclude that
\[
 \sum_b m_bV_{ab}=0,\qquad \sum_a V_{ab}=\tau_b H,\qquad
 H*M=\sum_bm_b\sum_a V_{ab}=\sum_a\sum_bm_b V_{ab}=0 .
\]
Here the interchange of summation is justified by local finiteness.
Indeed, the supports of $\tau_{-a}V_{ab}$ are uniformly bounded, and
$V_{ab}=0$ whenever $|a-b|>\diam E$.

\emph{From a finite sum to differences.}
We will also need the following dilation argument in
Appendix~\ref{app:move} (cf.~\cite{B,G,S,V,KS}). Translate
$H=\sum_z c_z\delta_z$ so that $c_0\ne0$. For any prime
$p>\sup_b|m_b|\sum_z|c_z|$, the multinomial theorem gives
\[
 0=H^{*p}*M\equiv\sum_z c_z^p\tau_{pz}M
   \equiv\sum_z c_z\tau_{pz}M\pmod p.
\]
Each weight in the last sum has absolute value less than $p$, so the
sum vanishes over the integers~\cite[Lemma~3.1]{Ch}. Let $q$ be the
product of the excluded primes. Since dilation preserves the bound,
iteration over the prime factors of $1+nq$ gives
\[
 \sum_z c_z\tau_{(1+nq)z}M=0\qquad(n\ge0).
\]
Let $S$ increase $n$ by one. As
$(S-\tau_{qz})\tau_{(1+nq)z}M=0$, applying
$\prod_{0\ne z\in\supp H}(S-\tau_{qz})$ leaves only
$c_0\bigl(\prod_{0\ne z\in\supp H}\Delta_{qz}\bigr)M=0$.
This proves~\eqref{eq:product}.

\emph{(ii) Periods and lattice cosets.}
We take a product of minimal length as in~\cite[proof of Theorem~B]{Ch}.
If $k=1$ we already have a period. Otherwise, let
\[
 M_i=\Bigl(\prod_{j\ne i}\Delta_{u_j}\Bigr)M,\qquad X_i=\supp M_i.
\]
By minimality of the length we have $M_i\ne0$, while the identity
$\Delta_{u_i}M_i=0$ shows that $u_i$ is a period. The hull of $M_i$ is a
continuous image of the hull of $M$ under a map commuting with
translations, and is therefore minimal. Take a compactly supported
continuous function whose integral against $M_i$ is nonzero. By
minimality, the translations for which the translated test function still
has nonzero integral against $M_i$ form a relatively dense set. As the
test function has compact support, we conclude that $X_i$ is relatively
dense.

The set $D'=D+\sum_{j=1}^k\{0,u_j\}$ has FLC and contains the support
of every subproduct applied to $M$.

Suppose $u_i,u_j$ are parallel. An irrational ratio would give
infinitely many bounded differences between progressions in $X_i$
and $X_j$, contrary to FLC of $D'$. Otherwise take a nonzero common
integer multiple $u$ and put $N=(\prod_{\ell\ne i,j}\Delta_{u_\ell})M$.
Telescoping gives
\[
 \Delta_{u_i}\Delta_{u_j}N=0\quad\Longrightarrow\quad
 \Delta_u^2N=0\quad\Longrightarrow\quad\Delta_uN=0,
\]
since the weights along each $u$-orbit are affine and bounded.
This contradicts minimality of the length.

Let $\mathcal K_0=\Z u_1+\Z u_2$. Since $X_1-X_2$ is locally finite
and $\mathcal K_0$-periodic, it lies in finitely many $\mathcal K_0$-cosets,
as does $X_1$ on fixing a point of $X_2$. For a covering radius $R$ of
$X_1$ we have $D'\subset X_1+D_R(D')$. Since $D_R(D')$ is finite,
finitely many $\mathcal K_0$-cosets cover $D'$.
Each $X_i$ contains a progression $x_i+\Z u_i$,
two of whose points must agree modulo $\mathcal K_0$. Thus some
positive multiple of each $u_i$ lies in $\mathcal K_0$, and
$\mathcal K=\sum_i\Z u_i$ is a lattice whose finitely many translates
cover $D$.
\end{proof}

\smallskip
\noindent\emph{A periodic set near $Y_0$.}
We may assume $M_0\ne0$, since otherwise $B_0$ is empty. As
$F*\delta_A=1$, we have $F*M=0$. Also, $\supp M$ has FLC by
Section~\ref{sec:differences}. If $M\ne0$, Lemma~\ref{lem:diff}(i)
gives a product annihilating $M$. Appending $\Delta_{p_v}$ gives one
annihilating $M_0$. If $M=0$, the factor $\Delta_{p_v}$ alone suffices.

Choose a shortest annihilating product with $u_i\ne0$, and write
\[
 \Delta_{u_1}\cdots\Delta_{u_k}M_0=0,\qquad
 N=\Bigl(\prod_{i<k}\Delta_{u_i}\Bigr)M_0,\qquad Y=\supp N.
\]
By minimality $N\ne0$, and $u_k$ is a period. Since $N$ is a continuous
translation-equivariant image of $\delta_A$ on $X$, its hull is minimal.
Thus $Y$ is relatively dense as in Lemma~\ref{lem:diff}(ii).
This argument does not require $Y_0$ to have FLC.

Put $T=\sum_{i<k}\{0,u_i\}$, with $T=\{0\}$ if $k=1$. Since
$Y\cup Y_0\subset Y_0+T$ and $Y_0$ lies in finitely many translates
of $A$, the projection $\pi(Y)$ is locally finite. Moreover,
\[
 D_R(Y\cup Y_0)\subset D_{R+\diam T}(Y_0)+(T-T).
\]
By Section~\ref{sec:differences} the right-hand side has finite
horizontal projection.

If $\pi(u_k)\ne0$, then $\pi(Y)$ is periodic and hence has FLC.
Otherwise we can lift any two points of $\pi(Y)$ to heights differing
by at most $|u_k|$. Thus
\[
 D_R(\pi(Y))\subset\pi\bigl(D_{R+|u_k|}(Y)\bigr),
\]
so $\pi(Y)$ again has FLC.

For a covering radius $R$ of $Y$ we now have
\[
 B_0\subset\pi(Y)+\pi\bigl(D_R(Y\cup Y_0)\bigr).
\]
The second summand is finite, so $B_0$ has FLC.

\subsection{Recovering the projection}

If $\mathcal V=\{v\}$, then $M_0=\delta_A$ and $B=B_0$, and we are done.
In general, however, entire columns may have disappeared in forming
$M_0$. To recover their first coordinates we will use a vertical average.

The vertical hull of $A$ is minimal, and all its members project
into the locally finite set $B$. For each $b\in B$, choose an open
interval $I_b$ meeting $B$ only at $b$. The members of the hull
meeting $I_b\times\R$ form a nonempty open set invariant under vertical
translations. Thus every member has projection $B$.

Choose $T_n\to\infty$ so that the orbit averages on the vertical hull
converge weakly to an invariant probability measure $\mathbb P$.
For $\varphi\in C_c(\R^2)$ the map
$A'\mapsto\langle\delta_{A'},\varphi\rangle$ is continuous on the hull.
Thus the averaged counting measures converge vaguely to the mean of
$\delta_{A'}$ under $\mathbb P$. By vertical invariance this mean has
the form $\mu\otimes dy$ for a positive measure $\mu$ on $\R$. In other
words,
\[
 \mathcal A_{T_n}\delta_A\longrightarrow\mu\otimes dy,\qquad
 \mathcal A_T\nu=\frac1T\int_0^T\tau_{(0,s)}\nu\,ds.
\]
We have $\supp\mu\subset B$. For $b\in B$, take a nonnegative
$\varphi\in C_c(I_b\times\R)$ positive at a center of $A$ over $b$.
Since $\mathbb P$ has full support by minimality,
\[
 \langle\mu\otimes dy,\varphi\rangle
 =\int\langle\delta_{A'},\varphi\rangle\,d\mathbb P(A')>0 .
\]
Hence $\mu(\{b\})>0$ for every $b\in B$, so $\supp\mu=B$.
Uniform separation gives $\sup_x\mu([x,x+1])<\infty$, i.e., $\mu$ is
\emph{translation bounded}.

Finally, for $\check F(z)=F(-z)$ and $\varphi\in C_c(\R^2)$ we have
$\check F*\varphi\in C_c(\R^2)$. We may therefore pass to the limit in
\[
 \langle 1,\varphi\rangle
 =\langle F*\mathcal A_{T_n}\delta_A,\varphi\rangle
 =\langle\mathcal A_{T_n}\delta_A,\check F*\varphi\rangle .
\]
This gives $F*(\mu\otimes dy)=1$, or equivalently $f*\mu=1$.

Since $\tau_{p_w}(\mu\otimes dy)=(\tau_{\pi(p_w)}\mu)\otimes dy$, we have
\[
 \mathcal A_{T_n}M_0\longrightarrow\mu_0\otimes dy,\qquad
 \mu_0=\Bigl(\prod_{w\ne v}\Delta_{\pi(p_w)}\Bigr)\mu,\qquad
 \supp\mu_0\subset B_0.
\]
The inclusion follows since every vertical translate of $M_0$ is
supported on the closed set $B_0\times\R$.

By Lemma~\ref{lem:steps} the $r=|\mathcal V|-1$ steps $\pi(p_w)$
are nonzero rational multiples of $|P|$. Choose $b>0$ with
$b/|P|\in\Q$ and $b/\pi(p_w)\in\Z$ for all $w\ne v$.
By telescoping, each $\Delta_{\pi(p_w)}$ divides $\Delta_b$, even for
negative steps. Thus $\Delta_b^r\mu$ is a finite linear combination
of translates of $\mu_0$, so its support has FLC.

By Lemma~\ref{lem:one-sided}, $f=c_E\one_P$. Hence $\sigma=c_E\mu$
satisfies
\[
 \supp\sigma=B,\qquad \one_P*\sigma=1,\qquad
 \supp(\Delta_b^r\sigma)\ \text{has FLC}.
\]
To show that $B$ lies in finitely many $b\Z$-cosets, we first
describe the weights of $\Delta_b^r\sigma$ on lattice cosets and
separate their contributions to the convolution.

\begin{lemma}[Finite frequency lists]\label{lem:freq}
Let $0\ne g\in L^1_c(\R)$ and let $\nu$ be a translation-bounded point
measure such that $g*\nu$ is constant. If $D=\supp\nu$ is nonempty and
has FLC, then there is a finite union of $t\Z$-cosets, $t>0$, containing
$D$. On any prescribed such union the weights admit a representation
\[
 \nu(\{b+nt\})=\sum_{\lambda}c_{b,\lambda}\lambda^n,\qquad |\lambda|=1.
\]
Here the coefficients may depend on the coset, but the list of bases is
finite and depends only on $g$ and the prescribed cosets.
\end{lemma}
\begin{proof}
If $g*\nu=0$, the uniqueness observation in Section~\ref{sec:isolated}
shows that the gaps in $D$ are bounded. If the convolution is a
nonzero constant, this follows from the bounded support of $g$.

For an interval $I$ put $V_I=\Span_{\C}\{\tau_{-b}\nu:b\in D\cap I\}$.
Fix a bounded interval $I_0$ of length greater than the diameter of the
essential support of $g$. By uniqueness, the convolution constant and
the weights on $(D-D)\cap I_0$ determine any element of $V_\R$. Hence
\[
 m(L):=\min_{x\in\R}\dim V_{[x,x+L]}
 \le \dim V_\R\le 1+|(D-D)\cap I_0|<\infty.
\]
Since $m$ is nondecreasing, it stabilizes at some $L$. Choose an
arbitrarily long closed interval $J$ attaining the minimum for its
length. For each closed $I\subset J$ of length $L$ we have
$m(L)\le\dim V_I\le\dim V_J=m(|J|)=m(L)$, so $V_I=V_J$.

By FLC there are only finitely many patterns $(D-b)\cap[0,L]$ for
$b\in D$. Since the gaps are bounded, for $J$ long enough we can find
distinct $b,b'\in D$ with $[b,b+L],[b',b'+L]\subset J$ and identical
patterns. For each common offset $a$,
$\tau_{b-b'}\tau_{-(b+a)}\nu=\tau_{-(b'+a)}\nu$. Hence
\[
 \tau_{b-b'}V_J=V_J,\qquad
 D-b\subset\bigcup_{\eta\in V_J}\supp\eta\subset D-D.
\]
The middle set is periodic and locally finite, so finitely many
$(b-b')\Z$-cosets cover $D$.

Now fix a finite union $\mathcal G$ of $t\Z$-cosets. For any
translation-bounded measure supported on $\mathcal G$ with constant
convolution with $g$, the convolution constant and the weights on
$\mathcal G\cap I_0$ determine the measure. These coordinates embed
the space of such measures in a finite-dimensional vector space.
Translation by $t$ acts invertibly on this space. By translation
boundedness the coordinates of $\tau_t^n\nu$ are bounded for
$n\in\Z$, for every measure $\nu$ in the space. Thus $\tau_t$ is diagonalizable with eigenvalues of
modulus one. Evaluating $\tau_t^{-n}\nu$ at $\{b\}$ gives the formula,
with bases drawn from the spectrum of $\tau_t^{-1}$ on this fixed space.
\end{proof}

We will use the following consequence of the Skolem--Mahler--Lech
theorem~\cite{SML}. A nonzero exponential sum on $\Z$ has only finitely
many zeros if no ratio of distinct nonzero bases is a root of unity.
Apply the theorem on each half-line, replacing the bases by their
inverses on the negative half-line. An infinite arithmetic progression
of zeros would contradict Vandermonde inversion, since the corresponding
powers of the bases are distinct.

\begin{samepage}
\begin{lemma}[Separating cosets]\label{lem:cosets}
Let $P\subset\R$ be a bounded measurable set of positive length. Suppose
that $\nu$ is a translation-bounded measure supported on finitely many
$t\Z$-cosets, $t>0$, and that $\one_P*\nu$ is constant. Then for some
$h=t/d$, $d\in\Z_{>0}$, the support is contained in finitely many cosets
$b_j+h\Z$ with $(b_i-b_j)/h$ irrational whenever $i\ne j$. Each of these
cosets contributes a constant to the convolution. Furthermore, if the
mean weight on any one of them is nonzero, then $|P|/h\in\Z$.
\end{lemma}
\end{samepage}
\begin{proof}
The case $\nu=0$ is immediate. Otherwise, group the offsets modulo
$t\Q$. Clearing denominators within the
groups, we obtain a common step $h=t/d$ such that each group lies in a
single $h\Z$-coset. We now apply Lemma~\ref{lem:freq} to these cosets.

Fix a base $\lambda=e^{2\pi i\theta}$, $0\le\theta<1$, write
$c_j=c_{b_j,\lambda}$ and suppose that $c_j\ne0$ for at least one index.
Let $\psi_\lambda(x)=\sum_n\lambda^n\one_P(x-nh)$. Since
$\psi_\lambda(x+h)=\lambda \psi_\lambda(x)$, distinct bases correspond to
distinct eigenspaces of translation. It follows that
$\sum_j c_j\psi_\lambda(x-b_j)$ is constant when $\lambda=1$ and vanishes
otherwise.

The function $\Psi(x)=e^{-2\pi i\theta x/h}\psi_\lambda(x)$ has period
$h$. Multiplying the equation for $\sum_j c_j\psi_\lambda(x-b_j)$ by
$e^{-2\pi i\theta x/h}$ and taking Fourier coefficients, we obtain
\[
 \widehat\Psi(n)\sum_j c_j e^{-2\pi i(n+\theta)b_j/h}=0
 \qquad(n\ne0).
\]
Since $(b_i-b_j)/h$ is irrational for $i\ne j$, the exponential sum has
only finitely many zeros by~\cite{SML}. Hence $\Psi$ agrees almost
everywhere with a trigonometric polynomial. In particular, $\psi_\lambda$
has a continuous representative. On the other hand, on any bounded
interval $\psi_\lambda$ takes only finitely many values, by the
boundedness of $P$. Thus it is constant, and
$\psi_\lambda(x+h)=\lambda\psi_\lambda(x)$ forces this constant to
vanish unless $\lambda=1$. This proves separation. A nonzero mean
weight requires the base $1$, in which case
\[
 \frac{|P|}{h}=\frac1h\int_0^h\psi_1(x)\,dx=\psi_1(x)\in\Z
 \qquad\text{for a.e. }x.
\]
\end{proof}

\begin{samepage}
\begin{lemma}[Recovering the support]\label{lem:recover}
Let $P$ be as above, and let $\sigma$ be a positive translation-bounded
measure with locally finite support such that $\one_P*\sigma=1$. Suppose
that $b>0$, that $b/|P|\in\Q$, and that $\nu=\Delta_b^r\sigma$ has FLC
support for some integer $r\ge1$. Then a finite union of $b\Z$-cosets
contains $\supp\sigma$.
\end{lemma}
\end{samepage}
\begin{proof}
Consider first a $b\Z$-coset disjoint from $\supp\nu$. On this coset the
weights of $\sigma$ have vanishing $r$th difference, so they form a
bounded polynomial sequence and hence are constant. By local
finiteness on $[0,b)$ only finitely many such cosets can carry positive
mass. This already proves the claim when $\nu=0$.

In the remaining case we have $\one_P*\nu=0$. Applying
Lemmas~\ref{lem:freq} and~\ref{lem:cosets}, we see that $\supp\nu$ is
contained in finitely many $h\Z$-cosets. It thus suffices to show that
$b/h\in\Q$, since each of these cosets would then meet only finitely many
$b\Z$-cosets.

Suppose for contradiction that $b/h$ is irrational. Fix
$x_0\in\supp\nu$. The cosets $x_0+kb+h\Z$, $k\in\Z$, are distinct,
so only finitely many of them meet $\supp\nu$. Let $k_0$ be the least
such index and put $x=x_0+k_0b$. For $n\in\Z$ and $j\ge0$ write
$u_{n,j}=\sigma(\{x+nh-jb\})$. By the choice of $k_0$,
\[
 0=\nu(\{x+nh-jb\})=\sum_{k=0}^r(-1)^k\binom rk u_{n,j+k}
 \qquad(j\ge1).
\]
For fixed $n$, boundedness again forces $u_{n,j}$ to be constant for
$j\ge1$. For large $n$ take $j_n=\floor{(x+nh)/b}\ge1$. The points
$x+nh-j_nb\in[0,b)$ are distinct by irrationality, so local finiteness
gives $u_{n,j_n}=0$ eventually. Evaluating at $j=0$, we obtain
\[
 v_n:=\nu(\{x+nh\})=\sigma(\{x+nh\})\ge0
 \qquad(n\text{ sufficiently large}).
\]
By our choice of coset, $v_n=\sum_\lambda c_\lambda\lambda^n$ is a
nonzero exponential sum with distinct bases of modulus one. By
Ces\`aro orthogonality and the eventual bound
$|v_n|^2\le\|v\|_\infty v_n$, we have
\[
 0<\sum_\lambda|c_\lambda|^2
 =\lim_{N\to\infty}\frac1N\sum_{n=1}^N|v_n|^2
 \le\|v\|_\infty\lim_{N\to\infty}\frac1N\sum_{n=1}^N v_n .
\]
Thus the mean weight of $\nu$ on $x+h\Z$ is positive.
Lemma~\ref{lem:cosets} gives $|P|/h\in\Z$, whence
$b/h=(b/|P|)(|P|/h)\in\Q$, a contradiction.
\end{proof}

\smallskip
\noindent\emph{Conclusion of the proof of Proposition~\ref{prop:flc}.}
Applying Lemma~\ref{lem:recover} to the measure $\sigma=c_E\mu$
constructed above, we see that $B=\pi(A)$ and hence $B-B$ are contained
in finitely many $b\Z$-cosets. In particular, $B$ has FLC, as
desired.\qed

\section{Decomposition into periodic regions}\label{sec:stable}

We use Proposition~\ref{prop:flc} to decompose a tiling into finitely
many families, each with a set of centers of finite local complexity.
We say that a tiling set $A$ lies on a \emph{grid} $\mathcal G$ if
\[
 \pi(A)\subset\mathcal G=\bigcup_{j=1}^r(b_j+h\Z),\qquad h>0.
\]

The main difficulty here is that an entire column of centers may disappear
on passing to a limit. We will choose the grid so that any tiling on it
misses at most finitely many sites, and so that deleting these sites leaves
each component of the projection graph connected. To see the relevance of
this condition, note that if the centers over one component failed to have
FLC, we could use
Lemma~\ref{lem:move} to split this component in a suitable limit.

\begin{proof}[Proof of Proposition~\ref{prop:decomposition}]
\emph{Choosing the grid.}
By Proposition~\ref{prop:flc} we may choose coordinates and a tiling
set whose horizontal projection has FLC. Passing to a minimal subsystem
of its vertical hull can only remove sites, since the projection is
closed. As in the preceding section, a vertical mean $\mu\otimes dy$
of the resulting tiling $A$ satisfies $\supp\mu=\pi(A)$ and $f*\mu=1$.
Thus $\pi(A)$ lies in a grid $\mathcal G_0$ by Lemma~\ref{lem:freq}.
On this grid we can isolate any column by a continuous cutoff in $x$,
so its coverage passes to the limit in $L^1_{\mathrm{loc}}$.

We retain $\mathcal G_0$ if no tiling on it has an isolated column.
Otherwise take such a column at $b$ and pass to a vertically minimal
limit of that tiling. The column still covers $(P+b)\times\R$ by itself.
Writing $\mu\otimes dy$ for a vertical mean of this limit and using
Lemma~\ref{lem:one-sided}, we obtain
\[
 \mu(\{b\})f(x-b)=\one_{P+b}(x),\qquad f=c_E\one_P.
\]
Thus $\sigma=c_E\mu$ satisfies $\one_P*\sigma=1$ and $\sigma(\{b\})=1$.
By Lemma~\ref{lem:cosets}, the coset $b+h\Z$ contributes a constant
to this convolution. The atom at $b$ alone contributes one on $P+b$,
so the constant is one. By positivity $\supp\sigma\subset b+h\Z$.
Translating by $-b$ horizontally, we may now take $h\Z$ as our grid.

On $h\Z$ the set of isolated sites has a period independent of the
vertically minimal system. Indeed, for a vertical mean $\mu\otimes dy$
of any such system, put $\omega_n=c_E\mu(\{nh\})$. Then
\[
 nh\text{ is an isolated site}\quad\Longleftrightarrow\quad\omega_n=1.
\]
The forward implication follows by averaging as above. Conversely, a
site of weight one leaves no room for a neighbor, since
$\one_P*(c_E\mu)=1$ and every occupied site has positive weight.

Since $P$ is bounded, $S(u)=\{n\in\Z:u+nh\in P\}$ takes only finitely
many values on $[0,h)$. Fix a nonempty value $S$ attained on a set of
positive measure. For almost every $u$ in this set,
\[
 1=(f*\mu)(u+jh)=\sum_{n\in S}\omega_{j-n}\qquad(j\in\Z).
\]
If $\omega_{n_0}=1$, put $y_j=\omega_{n_0+j}$ and $S'=S-\min S$. Then
$y_0=1$, $0\le y\le1$ and $\one_{S'}*y=1$. By Li and
Shi~\cite[Corollary~6.3]{LS} there is a $q=q(S)\in\Z_{>0}$ such that
$\omega_n=1$ if and only if $\omega_{n+q}=1$. Thus $qh$ is a common
period of the sets of isolated sites, including the empty set.

\smallskip
\noindent\textit{Removing redundant cosets.}
Let $h$ be the step of the chosen grid and let $\Lambda_f$ be the finite
list of bases in Lemma~\ref{lem:freq} for $g=f$ on this grid. Set $p=dh$,
where $d$ is a positive integer such that
\[
 \lambda,\lambda'\in\Lambda_f,\quad
 \lambda/\lambda'\text{ a root of unity}
 \quad\Longrightarrow\quad \lambda^d=(\lambda')^d.
\]
In the case of isolated columns we also require $q\mid d$. Delete
$p\Z$-cosets one at a time as long as the remaining grid supports a
tiling, and call the resulting grid $B_*$.

Every tiling on $B_*$ misses only finitely many sites. It suffices to
prove this for a vertically minimal limit, since such a limit can only
remove sites. By minimality of $B_*$ its projection $\supp\mu$ meets
every coset $b+p\Z$ of $B_*$. On each such coset,
\[
 \mu(\{b+np\})=\sum_{\lambda\in\Lambda_f}c_{b,\lambda}(\lambda^d)^n
 \qquad(n\in\Z)
\]
is therefore not identically zero. After collecting equal powers, no
ratio of distinct bases is a root of unity. By the Skolem--Mahler--Lech
theorem~\cite{SML} the sum has only finitely many zeros.

Averaging along a $(p,0)$-orbit gives an invariant probability measure
on the compact space of tilings on $B_*$. For each $b\in B_*$ the
condition $b\in\pi(A)$ is open, since the grid is discrete.
If the invariant event $B_*\setminus\pi(A)\ne\varnothing$ has positive
probability, condition on it and put $m(A)=\min(B_*\setminus\pi(A))$.
Then $m$ is measurable and $m(A+(p,0))=m(A)+p$. Its conditional law
would be a $p$-periodic probability measure on $\R$, which is
impossible. Thus some $A$ satisfies
$\pi(A)=B_*$. The same argument works in any nonempty compact
$(p,0)$-invariant family on this grid, even for labeled tilings.

\smallskip
\noindent\textit{Connectivity.}
Fix $A$ with $\pi(A)=B_*$. Translation by $p$ permutes the
nonsingleton components of $B_*$, of which there are only finitely
many by Lemma~\ref{lem:one-sided}. We may thus choose
$T\in p\Z_{>0}$ with $C+T=C$ for every such component $C$, taking
$T=p$ if there are none.

Let $A'$ be any tiling set on $B_*$. Suppose that deleting
$B_*\setminus\pi(A')$ isolates a site $b$ with a former neighbor $c$.
The isolated column at $b$ persists in a vertically minimal limit
$A''$ of $A'$. We must therefore be in the second case of the grid
construction, where the chosen grid is $h\Z$. The set of isolated
sites of $\pi(A'')$ has period $qh$. Since $p=dh$ and $q\mid d$,
every $b+np$, $n\in\Z$, is isolated in $\pi(A'')$. But
\[
 |(P+b+np)\cap(P+c+np)|=|(P+b)\cap(P+c)|>0 .
\]
Thus $\pi(A'')$ misses the entire coset $c+p\Z$, contrary to the
minimality of $B_*$. No new isolated site can arise.

Since only centers over a component $C$ can cover $U_C\times\R$, each $C$
retains at least one site. In particular, all isolated vertices remain. If
$C$ is nonsingleton, then every surviving component in $C$ is unbounded in
both directions by Lemma~\ref{lem:one-sided} and the preceding claim. To see
that there is only one such component, let $r_i$ be representatives of $C$
modulo $T$. Join $r_1$ by paths in $C$ to each $r_i$ and to $r_1+T$. For all
sufficiently large $n$, the translates of these paths by $nT$ avoid the
finitely many missing sites. Taken together, these translates connect all
vertices sufficiently far to the right. Since every surviving component
meets this part of $C$, we obtain the desired connectivity.

\smallskip
\noindent\textit{Finite local complexity.}
For each nonsingleton component $C$ let $A_C=A\cap(C\times\R)$.
Then
\[
 F*\delta_{A_C}=\one_{U_C\times\R},\qquad
 U_C+T=U_C,\qquad |U_C\cap[0,T)|>0.
\]
Since $E$ is bounded, $A_C$ is relatively dense.

If $A_C$ fails to have FLC, choose $a_n,b_n\in A_C$ with $b_n-a_n$
bounded and pairwise distinct. Translating $A$ and each pair by a
common vector in $T\Z\times\R$ depending on $n$, we may arrange that
$a_n\in[0,T)\times\{0\}$. The grid
leaves only finitely many choices for $a_n$ and $\pi(b_n-a_n)$. Thus,
on passing to a subsequence of the translated tilings $A_n$, we have
\[
 A_n\longrightarrow A_\infty,\qquad a_n=a,\qquad
 b_n=b+(0,\varepsilon_n),\qquad \varepsilon_n\to0.
\]
Both $B_*$ and $C$ are closed and $T$-periodic. Hence
$\pi(A_\infty)\subset B_*$ and $\pi(a),\pi(b)$ lie in the connected set
$C\cap\pi(A_\infty)$.

The $\varepsilon_n$ are distinct, so we may discard at most one term
to ensure $\varepsilon_n\ne0$. Thus $a$ and $b$ lie in distinct classes
of Lemma~\ref{lem:move}, and part~(ii) forces the line to be vertical.
By part~(i) each class has vertically invariant coverage and hence
consists of whole components, a contradiction.

\interlinepenalty=10000
Finally let $I$ be the set of isolated sites. If $I\ne\varnothing$,
take the set $Y$ of heights of one isolated column and use it at
every site in $I$. Each column still covers its own strip. By the
choice of $T$ and Lemma~\ref{lem:one-sided}, $I+T=I$ and $Y+t=Y$
for some $t>0$. Thus $I\times Y$ is fully periodic. Together with the
$A_C$ this gives
the required decomposition.
\end{proof}

\section{Retiling a periodic region}\label{sec:retile}

\subsection{Two cases}
Our objective is to obtain a new set of centers with the same coverage $G$
and two linearly independent periods. On passing to a minimal hull, we will
be able either to repeat the configuration of centers in a strip or to
modify the set of occupied sites on finitely many cosets of a single
lattice.

\begin{proof}[Proof of Proposition~\ref{lem:target}]
It suffices to preserve $G$ and find a full-rank lattice of periods
$\mathcal L$ with $\pi(\mathcal L)\subset T\Z$. Indeed,
\[
 \pi(\mathcal L)=L\Z\quad(L\in T\Z_{>0}),\qquad
 \mathcal L\cap\ker\pi=\Z(0,t)\quad(t>0),
\]
so $\mathcal L$ contains $(L,s)$ and $(0,t)$ for some $s$.

Choose a limit of translates with minimal hull. Passing to a subsequence,
write
\[
 A+(k_nT+r_n,y_n)\longrightarrow A_\infty,\quad
 k_n\in\Z,\quad 0\le r_n<T,\quad r_n\to r.
\]
Then $A+(k_nT,y_n)\to A_\infty-(r,0)$. Since the grid is closed and the
coverages converge in $L^1_{\mathrm{loc}}$, this last limit lies on the
original grid and has coverage $G$. It still has FLC, is relatively
dense and has minimal hull. We continue to denote it by $A$.

For any nonzero vertical vector $v$ we have
$F*\Delta_v\delta_A=\Delta_vG=0$. If $\Delta_v\delta_A\ne0$, the support of
this measure has FLC, and we may apply Lemma~\ref{lem:diff}(i). In either
case we obtain a product of differences annihilating $\delta_A$. By
minimality of the hull we may now apply part~(ii) of the lemma, which leads
to the following two cases.

\smallskip
\noindent\textit{Case 1. The centers have a period $u\ne0$.}
Choose $R$ with $E\subset B(0,R)$. Mark each $a\in A$ by
\[
 \bigl(\pi(a)\bmod T,\ (A-a)\cap\overline B(0,2R+|u|)\bigr)
\]
(cf.~\cite[Lemma~3.2]{Ch}). There are finitely many marks. By relative
density we can find equally marked centers $a,a+d$ with
$\operatorname{dist}(d,\R u)>4R$. In particular, $\pi(d)\in T\Z$.
Put $\ell=a+\R u$ and $V=\{x:\operatorname{dist}(x,\ell)\le2R\}$.
Then $(A\cap V)+d=A\cap(V+d)$, since a multiple of $u$ brings any
center in either strip into the corresponding marked patch.

Repeat the configuration between $\ell$ and $\ell+d$ by setting
\[
 S=\ell+[0,1)d,\qquad A'=\bigsqcup_{n\in\Z}\bigl((A\cap S)+nd\bigr).
\]
Within distance $R$ of a boundary the matching patches preserve the
coverage. Elsewhere only one strip contributes. Since $\pi(d)\in T\Z$,
we have $F*\delta_{A'}=G$. Both $u$ and $d$ are periods of $A'$.
As $\pi(A)$ is finite modulo $T$, some $m\in\Z_{>0}$ satisfies
$\pi(mu)\in T\Z$. We may thus take $\mathcal L=\Z(mu)+\Z d$.

\smallskip
\noindent\textit{Case 2. The centers have no nonzero period.}
By Lemma~\ref{lem:diff}(ii) we may choose a shortest product
$\prod_{i=1}^r\Delta_{u_i}$ annihilating $\delta_A$ with pairwise
nonparallel steps. Since $A$ has no nonzero period, $r\ge2$. The steps
generate a full-rank lattice $\mathcal K$ finitely many of whose cosets
cover $A$. For each $i$,
\[
 M_i=\Bigl(\prod_{j\ne i}\Delta_{u_j}\Bigr)\delta_A\ne0,\qquad
 \Delta_{u_i}M_i=0.
\]
Thus $\supp M_i$ contains an entire $u_i$-progression. As it lies in
finitely many translates of $A$, its projection is finite modulo $T$,
so $\pi(u_i)/T\in\Q$. Choose $m\in\Z_{>0}$ with
$\pi(m\mathcal K)\subset T\Z$. By telescoping,
\[
 \Delta_{mu_i}=\Bigl(\sum_{j=0}^{m-1}\tau_{ju_i}\Bigr)\Delta_{u_i},
 \qquad \Bigl(\prod_{i=1}^r\Delta_{mu_i}\Bigr)\delta_A=0.
\]

In coordinates with $m\mathcal K=\Z^2$, the coverage $G$ is
$\Z^2$-periodic and $\Gamma=A+\Z^2$ is a finite union of cosets.
Since each $mu_i$ preserves each coset, $b=\one_A$ satisfies the
same difference equation on $\Gamma$. Lemma~\ref{lem:fixedregion}
below gives a new set of centers with coverage $G$ and a finite-index
lattice of periods in $\Z^2$. In the original coordinates this gives
the required $\mathcal L\subset m\mathcal K$.
\end{proof}

\subsection{Keeping the covered region fixed}
Let $\Gamma$ be a finite union of distinct cosets of $\Z^2$. For a
function $b$ on $\Gamma$ write $\nu_b=\sum_{x\in\Gamma}b(x)\delta_x$.
For binary $b$ this is the counting measure of the occupied sites.

\begin{lemma}\label{lem:fixedregion}
Let $b:\Gamma\to\{0,1\}$, and suppose that $G=F*\nu_b$ is $\Z^2$-periodic.
Suppose further that $\Delta_{v_1}\cdots\Delta_{v_r}b=0$ on $\Gamma$, where
$r\ge2$ and the steps $v_i\in\Z^2$ are nonzero and pairwise nonparallel.
Then there exists a binary function $b'$ on $\Gamma$ which satisfies
$F*\nu_{b'}=G$ and has a full-rank lattice of periods in $\Z^2$.
\end{lemma}

\begin{proof}
We follow Chen's proof for $G=1$~\cite[\S\S4--6]{Ch}. The periodicity
of $G$ enters twice, first when we pass to a limit of translates and
then when we isolate a single direction.

\emph{The decomposition.}
In the proof of~\cite[Proposition~4.1]{Ch}, the directional averages
and the decomposition on residue classes use only the binary constraint
and the common difference equation. The limit is taken in the orbit
closure of the whole tuple, so the same translations $z_n\in\Z^2$
act on every coset. Here $F*\nu_{\tau_{z_n}b}=\tau_{z_n}G=G$.
On each compact set only finitely many sites contribute, and their
binary values eventually stabilize. Thus the limit still has coverage
$G$. Denoting it again by $b$, we obtain
\[
 b=c+\sum_i h_i,\qquad c:\Gamma\to\Z,\qquad
 \tau_{qz}c=c\ (z\in\Z^2),\qquad \tau_{qw_i}h_i=h_i
\]
for some $q\in\Z_{>0}$ and primitive $w_i\in\Z^2$ parallel to $v_i$.

On each class $x_0+q\Z^2\subset\Gamma$ there are three possibilities. In the
first case $b=c$ is constant. In the second case $c=0$ and only one $h_i$
can be nonzero. We refer to the binary entries of this function as
\emph{free}. In the third case $c=-1$ and three of the functions take the
form
\[
 h_i(x_0+qz)=\{\theta_0\det(w_i,z)+\eta_0\},
 \qquad 1,\theta_0,\eta_0\ \text{linearly independent over }\Q.
\]
Here the braces denote fractional parts, and the parameters may vary both
with the function and with the class. At each site the three values must sum
to $1$ or $2$. In all three cases the remaining terms vanish.

\emph{The row equations.}
Fix $i$ and choose $a_i\in\Z^2$ with $\det(w_i,a_i)=1$. Put
\[
 P_i=\prod_{j\ne i}\Delta_{qw_j},\qquad
 B_i=P_i\nu_b=P_i\nu_{h_i},\qquad F*B_i=P_iG=0.
\]
The first expression for $B_i$ gives bounded integer weights and the
second gives the period $qw_i$. The last equality holds since $r\ge2$
and every $qw_j$ is a period of $G$. These are precisely the properties
of $B_i$ used in the proof of~\cite[Proposition~5.2]{Ch}.

The rows $R_t=\{x\in\Gamma:\det(w_i,x)=t\}$ satisfy $R_{t+n}=R_t+na_i$
for $n\in\Z$. Only finitely many $t\in[0,1)$ give nonempty rows.
For each such $t$ choose representatives $x_j=s_jw_i+ta_i$,
$1\le j\le N$, modulo $\Z(qw_i)$ in $R_t$. Write $U_t(n)$ and $J_t(n)$
for the weight vectors of $\nu_{h_i}$ and $B_i$ at $x_j+na_i$.

For $k\in\Z$ put
\[
 f_k(y)=\int_\R F(sw_i+ya_i)e^{-2\pi\mathrm{i}ks/q}\,ds,\qquad
 L_{k,t}(v)=\sum_{j=1}^N v_j e^{-2\pi\mathrm{i}ks_j/q}.
\]
As in~\cite[(5.4)]{Ch}, taking the $k$th Fourier coefficient along
$w_i$ in $F*B_i=0$ gives
\[
 f_k*\sum_t\sum_{n\in\Z}L_{k,t}(J_t(n))\,\delta_{t+n}=0.
\]
Suppose $f_k\ne0$ in $L^1$. The vectors
$\bigl(L_{k,t}(J_t(n))\bigr)_t$ take only finitely many values.
Choose an integer $\ell$ greater than the diameter of the essential
support of $f_k$. Two identical blocks of length $\ell$ occur at
indices $n_1<n_2$. Since $0\le t<1$, the point measure in the display
and its translate by $n_2-n_1$ agree on $[n_2,n_2+\ell)$. Their difference
convolves to zero with $f_k$, so by uniqueness on the line
(Section~\ref{sec:isolated}) they agree everywhere. Thus $n_2-n_1$ is
a common period of the sequences $L_{k,t}(J_t(n))$ for this $k$.

Fix $t$ and suppress it in the notation. A finite subfamily spans the
forms $L_k$ with $f_k\ne0$, so the corresponding sequences have a
common positive integer period $T$. Put
$L=\Span_\R\{J(n+T)-J(n):n\in\Z\}$. Repeating any $v\in L$ along
the row gives zero coverage, since its $k$th Fourier coefficient
is $q^{-1}f_k(\cdot-t)L_k(v)=0$ for every $k$.

Choose $Q$ divisible by $q$, by the periods $T$ for all $i,t$, and by
every $q|\det(w_i,w_j)|$ with $i\ne j$. Writing
$w_j=d_jw_i+\det(w_i,w_j)a_i$ with $d_j\in\Z$, we obtain
\[
 J=\Bigl(\prod_{j\ne i}\Delta_{q\det(w_i,w_j)}\Bigr)U,\qquad
 \Delta_Q^r U(n)\in L.
\]
Indeed, the longitudinal shifts are multiples of $qw_i$, and
telescoping expresses $\Delta_Q^r U$ as a sum of signed translates
of $\Delta_Q J$, whose values lie in $L$ since $T\mid Q$.

Since $L$ is spanned by integer vectors, choose an integer matrix $M$
with $\ker M=L$. On each progression of step $Q$, the sequence $MU$
has vanishing $r$th difference and is bounded, hence constant.
For each integer $0\le b_0<Q$ this gives the row equation
of~\cite[(5.3)]{Ch},
\[
 H(m)=U(b_0+Qm),\qquad MH(m)=C,\qquad C=MU(b_0).
\]
Call each such progression a row group. Replacing $x_j$ by $x_j+b_0a_i$
gives $H_j(m)=h_i(x_j+mQa_i)$ in the new notation. Since $\ker M=L$,
\[
 v\in\ker M\quad\Longrightarrow\quad
 F*\Bigl(\sum_{j=1}^N v_j\sum_{n\in\Z}
 \delta_{x_j+nqw_i}\Bigr)=0.
\]
Translation gives the same conclusion on every row in the group.

\emph{The site condition.}
Write $x_j=x_0+qz_0$. Since $q\mid Q$,
$x_j+mQa_i=x_0+q(z_0+m(Q/q)a_i)$ stays in the same class. Thus each
fractional entry is of the form
\[
 H_j(m)=\{\theta m+\eta\},\qquad
 \theta=(Q/q)\theta_0,\quad \eta=\eta_0+\det(w_i,z_0)\theta_0.
\]
In particular, $1,\theta,\eta$ remain linearly independent over $\Q$.

Fix a class $x+Q\Z^2$ of the third kind. At $x$ write the three
fractional entries as $\{\theta_\ell m_\ell+\eta_\ell\}$, where
$m_\ell$ is the row index in direction $i_\ell$. Since
$Qz-Q\det(w_i,z)a_i\in\Z(qw_i)$, translation by $Qz$ preserves the
longitudinal position~\cite[(6.3)]{Ch}. The site condition becomes
\[
 \sum_{\ell=1}^3
 \bigl\{\theta_\ell\bigl(m_\ell+\det(w_{i_\ell},z)\bigr)+\eta_\ell\bigr\}
 \in\{1,2\}\qquad(z\in\Z^2).
\]

\emph{The row condition.}
Let $H_{\mathrm{fr}}(m)$ retain the fractional entries of $H(m)$
and vanish elsewhere. Let $I$ index the free positions, including
those that are constant on this progression. The row admits a binary
completion precisely when
\[
 C-MH_{\mathrm{fr}}(m)\in\mathcal R,\qquad
 \mathcal R=\{Me:e\in\{0,1\}^N,\ e_j=0\text{ for }j\notin I\}.
\]
The original row witnesses this condition. Each free site belongs to
a single row in its designated direction, so the choices are independent.

\emph{Periodic replacement.}
Let $V$ be the rational span of $1$, all slopes and intercepts and
all entries of the vectors $C$. The site and row conditions form a
finite family of the type in~\cite[Lemma~6.1]{Ch}, with integer affine
arguments and finite target sets $\{1,2\}$ and $\mathcal R$.
The lemma gives a single $\Q$-linear map $\Phi:V\to\Q$ fixing $1$
and preserving all these conditions. Replacing $\{\theta m+\eta\}$
by $\{\Phi(\theta)m+\Phi(\eta)\}$ gives a periodic vector
$H'_{\mathrm{fr}}(m)$ with $\Phi(C)-MH'_{\mathrm{fr}}(m)\in\mathcal R$.

For each $v\in\mathcal R$ fix a binary vector $e(v)$ supported on $I$
with $Me(v)=v$. Then
\[
 H'(m)=H'_{\mathrm{fr}}(m)+e\bigl(\Phi(C)-MH'_{\mathrm{fr}}(m)\bigr),
 \qquad MH'(m)=\Phi(C).
\]
Take a common period $D$ of these vectors over all groups and
directions. Each $h'_i$ has periods $qw_i$ and $DQa_i$. By the site
conditions $b'=c+\sum_i h'_i$ is binary. Its periods include the
finite-index sublattice $q\Z^2\cap\bigcap_i(\Z(qw_i)+\Z(DQa_i))$
of $\Z^2$.

\emph{Preservation of coverage.}
Since $\Phi$ need not commute with taking fractional parts, we compare
$H'$ with $\Phi(H)$. Every original entry lies in $V$, as taking a
fractional part subtracts an integer. Applying $\Phi$ entrywise and
using the integrality of $b,c,M$ gives
\[
 b=c+\sum_i\Phi(h_i),\qquad M\Phi(H)=\Phi(C)=MH'.
\]
Thus each row of $h'_i-\Phi(h_i)$ lies in $\ker M$ and contributes
zero after convolution with $F$. Only finitely many rows meet $K-E$
for any compact $K$, so summing gives $F*\nu_{b'}=F*\nu_b=G$.
\end{proof}

\section{An integer model}\label{sec:model}

In~\eqref{centers}, multiplying heights by $D$ and undoing the shear
in the second family yields the two periodic subsets
\[
 \{(h,Dy):(h,y)\in\Lambda_0\},\qquad
 \{(h,Dy-D\beta h):(h,y)\in\Lambda_1\}
\]
of $\Z^2$. Every planar tile admits a similar description if we allow the regions
covered by the individual families to change.

\begin{samepage}
\begin{proposition}\label{prop:model}
After an invertible linear change of coordinates, every planar tile admits a
tiling whose set of centers is of the form
\begin{equation}\label{eq:model}
 \bigsqcup_{i=1}^m
 \{(n,\ell+\gamma_i n):(n,\ell)\in A_i\},\qquad
 A_i\subset\Z^2,\quad A_i+H\Z^2=A_i
\end{equation}
for some positive integer $H$. Furthermore, the shear rates may be chosen so
that $\gamma_i-\gamma_j$ is irrational whenever $i\ne j$.
\end{proposition}
\end{samepage}

\begin{proof}
For the tiling of Section~\ref{sec:join}, choose $N\in\Z_{>0}$
such that $N(s_i-s_j)/t\in\Z$ whenever $(s_i-s_j)/t\in\Q$.
The replacements
\[
 (a,s_i)\mapsto N(a,s_i),\qquad
 D_i\mapsto\bigsqcup_{j=0}^{N-1}\bigl(D_i+j(a,s_i)\bigr)
\]
leave each family of centers unchanged. With the new $a,s_i$, scale
$(x,y)\mapsto(x/a,y/t)$ and put $\gamma_i=s_i/t$. As
\[
 \mathcal L_i=\Z(1,\gamma_i)+\Z(0,1),\qquad
 \mathcal L_i=\mathcal L_j\ \Longleftrightarrow\ \gamma_i-\gamma_j\in\Z,
\]
merging equal lattices leaves only pairwise irrational differences.

Write $D_i$ for the scaled offsets and set
\[
 F_i(x,y)=\sum_{n,\ell\in\Z}F\bigl(a(x-n),t(y-\gamma_i n-\ell)\bigr),
 \qquad T_i=\sum_{d\in D_i}\tau_d.
\]
Each $\tau_d F_i$ counts part of the tiling, so $F_i$ is binary.
Averaging over the vertical period eliminates the shear and gives
the common mean
\[
 g(x)\mathrel{:=}\int_0^1 F_i(x,y)\,dy=t^{-1}\sum_{n\in\Z}f(a(x-n)).
\]
Scaling and merging preserve the vertical invariance of each coverage
in Section~\ref{sec:join}. Hence
\[
 T_iF_i=T_i g\in\{0,1\},\qquad Tg=1,\qquad T=\sum_iT_i.
\]

\emph{Multiplying the offsets.}
We claim that multiplying all the offsets by any prime $p>M=\sum_i|D_i|$
again yields a tiling. Indeed, we have $T^p g=T^{p-1}1=M^{p-1}$. Each mixed
term in the expansion of $T^p g$ has coefficient divisible by $p$ and
contains a factor $T_i$. By commutativity the remaining factors act on the
integer-valued function $T_i g$. We can thus work modulo $p$ even though $g$
need not be integer-valued. Expanding each $T_i^pF_i$ in turn, we obtain
\[
 1\equiv M^{p-1}=T^p g\equiv\sum_iT_i^p g
 =\sum_iT_i^pF_i\equiv\sum_i\sum_{d\in D_i}\tau_{pd}F_i\pmod p .
\]
For the new coverage $G_{i,p}=\sum_{d\in D_i}\tau_{pd}F_i$ we have
\[
 0\le G_{i,p}\le\sum_jG_{j,p}\le M<p,\qquad
 G_{i,p}\equiv T_i^p g\pmod p.
\]
Hence $\sum_jG_{j,p}=1$ almost everywhere, and each $G_{i,p}$ is
determined by a function of $x$ alone. We may therefore iterate the
argument.

\emph{Making the offsets rational.}
We express each $d\in D_i$ in the basis $(1,\gamma_i),(0,1)$ and collect all
the resulting coordinates into a vector $X$. We may write
\[
 X=b+B\theta,\qquad
 b\in\Q^{2M},\quad B\in\Z^{2M\times r},\quad \theta\in\R^r,
\]
where $1,\theta_1,\ldots,\theta_r$ are linearly independent over $\Q$.
Indeed, we can take a basis of the rational span of $1$ and the coordinates
of $X$, choosing $1$ as the first basis element and rescaling the remaining
elements to clear denominators.

Choose $q\in\Z_{>0}$ with $qb\in\Z^{2M}$ and $p\mid q$ for every
prime $p\le M$. All prime factors of $1+nq$ exceed $M$, so we may
multiply the offsets by $1+nq$ for any $n\ge1$. By Kronecker's theorem
there is a sequence $n_j$ with $n_jq\theta\to-\theta$ modulo $\Z^r$.
Consequently,
\[
 (1+n_jq)X\equiv b+B(\theta+n_jq\theta)\longrightarrow b
 \pmod{\Z^{2M}}.
\]
Taking each offset modulo its own lattice, continuity of translations
in $L^1_{\mathrm{loc}}$ shows that the limit still tiles the plane.
As $|E|>0$, no two centers can coincide in the limit.

Let $B_i$ consist of the coordinate pairs of $b$ belonging to family
$i$. Choose $H\in\Z_{>0}$ with $Hb\in\Z^{2M}$. Scaling both axes by
$H$ and undoing the shear in family $i$ gives
$A_i=HB_i+H\Z^2\subset\Z^2$. The scaling preserves all shear rates,
which proves~\eqref{eq:model}.
\end{proof}

For $\Omega_\star$, the scaling at the beginning of this section yields
$H=4k$ and shear rates $0$ and $D\beta=\alpha/(4k)$. A single shear rate
would give a fully periodic tiling, which we ruled out in
Section~\ref{sec:obstruction}. Thus in this example two shear rates are both
necessary and sufficient.

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}

The authors used GPT6.3 Astra to generate and check the proofs and
to write the manuscript.

\clearpage
\begingroup
\small
\setlength{\labelsep}{.6em}

\endgroup

\clearpage
\appendix
\section{Constructing the two partitions}\label{app:tables}

From the identity $L_p\oplus H_p=\Z_{p^2}$ we have $F_0\oplus F_1=J$
(cf.~\cite[Definition~3.1]{LaL}). The difficulty is to obtain the
two partitions from a single list of triples. For this purpose we draw
on the construction of common complements in~\cite[Proposition~2.1]{KM}
and of their positive-definite weak analogues in~\cite[Eq.~(8.21)]{FK}.

\begin{proof}[Proof of Lemma~\ref{lem:tables}]
\emph{Step 1. What the output determines.}
Write $J=U\times V$, where $U=\Z_9\times\Z_{25}$ and $V=\Z_{49}$.
For a triple $(\xi,w_0,w_1)$ write
\[
 w_0=(u',v'),\qquad w_1=(u,v),\qquad
 g=(\xi,x,y)=(\xi,u'-u,v'-v).
\]
Given a row $w_t$ and an output
$(\omega,X,Y)\in\Z_4\times(J\setminus F_t)$, we seek a unique
triple with $(\omega,X,Y)\in A_t+g$. Since $d=\omega-\xi$ in $\Z_4$, it
suffices for row independence to recover $\xi$ from the output alone.

For $u=(a_3+3i,a_5+5j)$, with $a_3,i\in L_3$ and $a_5,j\in L_5$,
write $\rho(u)=(a_3,a_5)\in\Z_3\times\Z_5$ for its low digits and
$(i,j)$ for its high digits. Use primes for the digits of $u'$.
From the definitions of $A_0,A_1$ we have
\[
 \begin{aligned}
 \mathcal T_0:\quad X\in x+(H_3\times H_5)
   &\ \Longrightarrow\ r=\rho(x)=\rho(X),\\
 \mathcal T_1:\quad \omega\in\xi+H_2
   &\ \Longrightarrow\ \epsilon=[\xi]_2=[\omega]_2,\\
 Y\in y+H_7
   &\ \Longrightarrow\ \ell\equiv y\equiv Y\pmod7,
 \end{aligned}
\]
where $\ell\in[-3,3]$ is the centered residue.

\smallskip
\noindent\emph{Step 2. Filling the arrays.}
We next describe how to assign labels $r$ to the pairs
$(\epsilon,\ell)$. Of the fourteen nonzero labels we reserve
$z_\epsilon=(0,2-\epsilon)$ for $\epsilon=0,1$. We partition the
remaining twelve labels into six pairs, one for each
$(\epsilon,|\ell|)$ with $|\ell|=1,2,3$.

For each choice of $u',\epsilon,\ell$ we form a $3\times5$ array.
The position $(i,j)$ of a cell specifies the high digits of $u$,
while its label $r$ determines the low digits by
$\rho(u)=\rho(u')-r$.

For $\ell\ne0$ we put $z_\epsilon$ in cell $(0,0)$ and use seven
cells for each label of the prescribed pair, in positions independent
of $u'$. For $\ell=0$ the rule and the example $(i',j')=(1,2)$ are
as follows, with $z=z_\epsilon$ and a dash for the omitted cell.
\[
 r(i,j)=
 \begin{cases}
  \text{--},&(i,j)=(i',j'),\\
  z,&i\ne i',\ j\ne0,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad
 \begingroup
 \tablerules
 \setlength{\arraycolsep}{.48em}
 \begin{array}{cccccc}
  \toprule
  i\backslash j&0&1&2&3&4\\
  \midrule
  0&0&z&z&z&z\\
  1&0&0&\text{--}&0&0\\
  2&0&z&z&z&z\\
  \bottomrule
 \end{array}
 \endgroup
\]

\noindent\emph{Step 3. From cells to triples.}
We take the components of $(\ell,i'-i,j'-j)$ to be the centered
residues modulo $7,3,5$, respectively. Only the omitted cell has all
three components zero. We set $\delta=0$ if the first nonzero
component is positive and $\delta=1$ if it is negative, and let
$\xi=\epsilon+2\delta$.

Fix $u',\epsilon,\delta$. For each $|\ell|=1,2,3$ exactly one sign
contributes. For $\ell=0$ the sign condition selects one whole row
with $i\ne i'$ and two cells with $i=i'$. Hence the multiplicities
are
\[
 \tablerules
 \setlength{\arraycolsep}{.9em}
 \begin{array}{lccc}
  \toprule
  & z_\epsilon & \text{Each of the six paired labels} & 0\\
  \midrule
  \ell\ne0 &3&7&0\\
  \ell=0   &4&0&3\\
  \midrule
  \text{Total}&7&7&3\\
  \bottomrule
 \end{array}
\]
We index the copies of each nonzero label by $f=0,\ldots,6$ and
the zeros by $f=1+3\epsilon,\ldots,3+3\epsilon$.

Use the same indexing for all $v\in V$. For each retained cell and
each $v\in V$ include the triple $(\xi,(u',v'),(u,v))$, where
\[
 v'=\begin{cases}
 [v+\ell]_7+7f,&r\ne0,\\
 v+7f,&r=0
 \end{cases}
 \qquad\text{in } V .
\]
Note that $y\equiv\ell\pmod7$ in either case, as $r=0$ occurs only
when $\ell=0$.

\smallskip
\noindent\emph{Step 4. Checking the partitions.}
We first consider a fixed row $(u,v)$ of $\mathcal T_1$. As we saw
in Step~1, the output determines $\epsilon,\ell$. Write
$X=(X_3,X_5)$, $x=(x_3,x_5)$ and $r=(r_3,r_5)$. Since
$X\in x+(L_3\times L_5)$, knowing $r$ determines $x$ by
$x_p=X_p-[X_p-r_p]_p$ for $p=3,5$.
For $\ell\ne0$ the label at $(i,j)$ is independent of $u'$.
For $\ell=0$ we have $r_3=0$, so $X_3-[X_3]_3=3(i'-i)$ in $\Z_9$.
If $i'\ne i$, the label is $z_\epsilon$ for $j\ne0$ and zero
otherwise. If $i'=i$, then $r=0$ and
$X_5-[X_5]_5=5(j'-j)$ in $\Z_{25}$. Thus the omitted cell
corresponds precisely to
\[
 \ell=0,\quad X_3\in L_3,\quad X_5\in L_5,
 \qquad\text{equivalently}\qquad (X,Y)\in F_1.
\]
Outside this set the output alone gives the first nonzero entry of
$(\ell,i'-i,j'-j)$ in centered residues, hence $\delta$, $\xi$ and $d$.

We can now identify the array from $u'=u+x$ and the cell from
$(i,j)$. The index $f$ of this cell determines $v'$ by Step~3.
Finally, $Y\in y+H_7$ since $Y\equiv\ell\equiv v'-v\pmod7$. This
proves both the existence and the uniqueness of the required triple.

Now fix a row $(u',v')$ of $\mathcal T_0$. The output gives
$r=\rho(X)$. For $r\ne0$ the label determines $\epsilon$, while
$v'$ gives $f=\lfloor[v']_{49}/7\rfloor$. For $r=0$ we have
\[
 Y\in7f+L_7,\qquad f=\lfloor[Y]_{49}/7\rfloor,\qquad
 \epsilon=\lfloor(f-1)/3\rfloor\quad(f\ne0).
\]
Here $f=0$ is excluded, precisely the case $(X,Y)\in F_0$.
In either case the output determines $d=[\omega-\epsilon]_2$ and
$\xi=\omega-d$ in $\Z_4$.
Since $\xi=\epsilon+2\delta$, the data $u',\epsilon,\delta,r,f$
determine a unique cell.
For $r=0$ take $v=v'-7f$. For $r\ne0$ the seven lifts of
$[v'-\ell]_7$ give all $y\in\ell+H_7$ once each. Since
$V=\bigsqcup_{y\in\ell+H_7}(y+L_7)$, exactly one lift works,
namely $v=v'-y$ with $y=Y-[Y-\ell]_7$.
\end{proof}

\subsection*{Larger examples}
\addcontentsline{toc}{subsection}{Larger examples}
Let $s\ge1$ be odd and set $K=ks$. We replace $k$ by $K$ in the
construction of $\Omega_\star$ in Section~\ref{sec:tile} and in the
definition of $\Lambda_0$. Thus $N=6K$, $D=2K$ and $\beta=\alpha/(4KD)$.
Each admissible residue $[b]_k$ occurs $s$ times, giving $210s$
columns of each type. The common indices are $n=b=4kj$,
$0\le j<s$, with $d=0$. At such an index the two cells coincide if
and only if
\[
 K\mid4kj\quad\Longleftrightarrow\quad s\mid4j
 \quad\Longleftrightarrow\quad j=0.
\]
Thus the cut and the merger at $n=0$ leave
$2\cdot210s+1-1=420s$ rectangles. Both counts still apply since
$K\equiv7\pmod{14}$.

We keep the same tables, with $0\le w_t<k$. The map
$\pi_K:\Z_{4K}\to\Z_4\times J$ satisfies
\[
 \pi_K(n)=([Kn]_4,[n]_k),\qquad
 \ker\pi_K=4k\Z/4K\Z,\qquad |\ker\pi_K|=s.
\]
For a column of index $n$ we still have $[Kn]_4=d$ since
$K^2\equiv1\pmod4$. For each triple let $\widehat g$ be the unique
integer in $[0,4k)$ with $\pi_K(\widehat g)=(\xi,w_0-w_1)$.
We replace the definition
of $\Lambda_1$ in~\eqref{centers} by
\[
 \Lambda_1=\bigcup_{(\xi,w_0,w_1)\in\mathcal D}
 \{(h,\beta h+q/D): h\in\widehat g+4K\Z,\ q\in w_0+k\Z\}.
\]

If $[m]_k\in F_t$, only $\Lambda_0$ contributes, and the conditions
$4\mid b$ and $b\equiv m\pmod K$ select a unique pair. Otherwise
each row determines a triple for the output $\pi_K(m)$. Since every
residue modulo $4K$ mapping into $A_t$ occurs precisely once in $S_t$,
the congruence $n\equiv m-\widehat g\pmod{4K}$ selects a unique
column. Since $q-th\equiv w_t\pmod k$, the starting points modulo $K$
in this row are
\[
 D\beta(m-dK)+tm+w_t+jk,\qquad 0\le j<s.
\]
The first two terms are independent of the row, and
$\Z_K=\bigsqcup_{j=0}^{s-1}(jk+\{0,\ldots,k-1\})$. Thus the unit
intervals partition the circle.

\section{Separating the shifts}\label{app:split}

\begin{lemma}[Separation]\label{lem:split}
Let $X$ be a finite multiset in an abelian group $G$ and let
$u_1,\ldots,u_m\in G$. Declare $i\sim j$ if $u_i-u_j$ has finite order. For $\sigma_i=\pm1$ we have
\[
 \sum_{i=1}^m\sigma_i\tau_{u_i}X=0
 \quad\Longrightarrow\quad
 \sum_{i\in C}\sigma_i\tau_{u_i}X=0
 \quad\text{for every equivalence class }C,
\]
where the equalities hold pointwise.
\end{lemma}

\begin{proof}
By the structure theorem for finitely generated abelian groups, write
\[
 \langle u_1,\ldots,u_m,\supp X\rangle\simeq T\oplus\Z^r,\qquad
 u_i=(t_i,n_i),\qquad |T|<\infty.
\]
Then $i\sim j$ if and only if $n_i=n_j$. For each character $\chi$
of $T$, put $\widehat X_\chi(z)=\sum_{t,n}X(t,n)\chi(t)z^n$.
The substitution $(t,n)\mapsto\chi(t)z^n$ gives
\[
 \widehat X_\chi(z)\sum_{n\in\Z^r}
 \Bigl(\sum_{i:n_i=n}\sigma_i\chi(t_i)\Bigr)z^n=0.
\]
If $\widehat X_\chi\ne0$, the coefficients of the second factor
vanish since the Laurent polynomial ring is an integral domain.
Thus, whether or not $\widehat X_\chi=0$,
\[
 \widehat X_\chi(z)\,z^n\sum_{i:n_i=n}\sigma_i\chi(t_i)=0
 \qquad(n\in\Z^r).
\]
Fourier inversion on $T$ proves the claim.
\end{proof}

\section{Proof of the displacement lemma}\label{app:move}

\begin{proof}[Proof of Lemma~\ref{lem:move}]
We refer to the displacement classes as \emph{colors}. We first find
a direction of invariance locally. The boundaries between the colors
will then force a common direction throughout the plane.
For a bounded open ball $W$, choose a ball $W'$ containing
$W-E+B(0,1)$ with $\partial W'\cap A=\varnothing$.
For all sufficiently large $n$, the matching on $W'$ gives
\[
 A_n\cap W'=\{a+h_a(n):a\in A\cap W'\},\qquad |h_a(n)|<1.
\]
This accounts for every tile meeting $W$ before or after displacement.
For large $n$ and all $a,b$ on this finite list, $h_a(n)=h_b(n)$
if and only if $a,b$ have the same color. Numbering the colors on the
list from $1$ to $m$ and writing $h_j(n)$ for the displacement of
color $j$, we thus have on $W$
\[
 \sum_{j=1}^m F_j=1,\qquad \sum_{j=1}^m\tau_{h_j(n)}F_j=1 .
\]
Thus $\mathbf F=(F_1,\ldots,F_m)^{\mathsf T}$ takes values
in the standard basis $\{e_1,\ldots,e_m\}$ almost everywhere.

\smallskip
\noindent\textit{A determinant of translations.}
If $m=1$, the coloring is constant on $W$, so suppose that $m>1$.
Varying $n$ gives equations in the same $m$ functions $F_j$.
To eliminate all but one at a time, form the matrix $M$ of commuting
operators
\[
 M_{1j}=I,\qquad M_{ij}=\tau_{h_j(n_i)}
 \quad (2\le i\le m,\ 1\le j\le m).
\]
We choose the $n_i$ so that all sums of one shift from each row
$2,\ldots,m$ are distinct. Indeed, put
$P_2=\{h_j(n_2):1\le j\le m\}$, so $|P_2|=m$. For $i>2$ take
$n_i$ so large that
\[
 2\max_j|h_j(n_i)|<\min_{\substack{s,t\in P_{i-1}\\ s\ne t}}|s-t|.
\]
The $m$ new sums from each $s$ are distinct, and different $s$ give
disjoint sets. Thus
$P_i=\bigsqcup_{j=1}^m(P_{i-1}+h_j(n_i))$ has $m^{i-1}$ elements.

Fix a compact set $K\subset W$ and a compact neighborhood $K'\subset W$
of $K$. Put $\rho=\max_{i\ge2,j}|h_j(n_i)|$ and $r_0=(m-1)\rho$.
Every shift in the adjugate of $M$ has length at most $r_0$.
Thus, if $r_0<\operatorname{dist}(K',\partial W)$, we obtain
\[
 M\mathbf F=M e_1\ \text{on } W
 \quad\Longrightarrow\quad
 (\det M)(\mathbf F-e_1)=(\det M)\mathbf F=0\ \text{on } K'.
\]
Here $\det M$ annihilates constants. Its expansion
\[
 \det M=\sum_{\sigma\in \mathfrak S_m}
  \operatorname{sgn}(\sigma)\,\tau_{\sum_{i=2}^m h_{\sigma(i)}(n_i)}
\]
has $N=m!$ distinct translations, since $\sigma(2),\ldots,\sigma(m)$
determine $\sigma$.

Subtract the shift for the identity permutation from all the shifts
in the determinant. Write the resulting operator as $Q_1$, where
\[
 Q_d=\sum_{z\in Z}c_z\tau_{dz},\qquad
 0\in Z,\quad c_z=\pm1,\quad R=\max_{z\in Z}|z|\le2r_0 .
\]
To localize the dilation argument of Lemma~\ref{lem:diff}(i), put
$K'_{-s}=\{x\in K':\operatorname{dist}(x,\partial K')>s\}$.
Centering the determinant gives $Q_1\mathbf F=0$ on $K'_{-r_0}$.
For every positive integer $d$ with no prime factor at most $N$,
we claim that
\[
 Q_d\mathbf F=0\quad\text{on }K'_{-(r_0+(d-1)R)} .
\]
Indeed, if this holds for $d$ and $p>N$ is prime, applying $Q_d$
another $p-1$ times costs at most $(p-1)dR$ in distance to the
boundary. On the smaller set,
\[
 0=Q_d^p\mathbf F\equiv Q_{dp}\mathbf F\pmod p .
\]
Each coordinate on the right is an integer of absolute value at most
$N<p$. This proves the claim by induction.

Let $q$ be the product of all primes at most $N$. The claim applies to
$d=1+kq$ for $0\le k<N$. Let $S$ increase $k$ by one and apply
$\prod_{z\in Z\setminus\{0\}}(S-\tau_{qz})$ to $Q_{1+kq}\mathbf F$
at $k=0$. A term containing $j$ factors $S$ translates
$Q_{1+jq}\mathbf F$ by at most $(N-1-j)qR$. The total distance
required inside $K'$ is therefore at most
\[
 r_0+jqR+(N-1-j)qR\le C_m\rho,\qquad
 C_m=(m-1)\bigl(1+2(N-1)q\bigr).
\]
If $C_m\rho<\operatorname{dist}(K,\partial K')$, every term vanishes
on $K$. As each factor eliminates the summand indexed by its nonzero
shift $z$, we obtain
\[
 \Bigl(\prod_{z\in Z\setminus\{0\}}\Delta_{qz}\Bigr)\mathbf F=0
 \quad\text{on }K .
\]

\smallskip
\noindent\textit{From differences to directions.}
As the steps $qz$ need not tend to zero at the same rate, we
normalize each difference by the length of its own step. Writing
$D_v=v\cdot\nabla$, we have for any unit vector $v$ and any $h>0$
\[
 \frac{\Delta_{hv}}{h}=\int_0^1\tau_{thv}D_v\,dt .
\]
With $W$ and its list of colors fixed, choose a sequence of matrices
as above with $\rho\to0$. Index the centered shifts by permutations,
so that $z_{\mathrm{id}}=0$. Pass to a single subsequence on which
$z_\sigma/|z_\sigma|\to v_\sigma$ for every $\sigma\ne\mathrm{id}$.
For any test function supported in $W$, take $K$ to be its support
and choose $K'$ as above. Both distance bounds hold eventually along
this subsequence. In the integral identity, all translates of the
test function have support in a common compact subset of $W$ and
converge with all derivatives to the test function. Normalizing each
factor separately, we obtain
\[
 0=\lim_{\rho\to0}
 \left(\prod_{\sigma\ne\mathrm{id}}
   \frac{\Delta_{qz_\sigma}}{|qz_\sigma|}\right)\mathbf F
 =\left(\prod_{\sigma\ne\mathrm{id}}D_{v_\sigma}\right)\mathbf F
 \quad\text{in }\mathcal D'(W).
\]
We next use the finite range of the coloring to remove repeated
directions one at a time. After changing signs if necessary, suppose
that
\[
 D_v^2D_{w_1}\cdots D_{w_d}\mathbf F=0,\qquad
 H_h=\Delta_{hw_1}\cdots\Delta_{hw_d}\mathbf F .
\]
On a smaller ball $\Delta_{hv}^2H_h=0$ for all sufficiently small
$h$, by the same integral identity. Each $H_h$ takes at most
$m^{2^d}$ values, being a fixed signed sum of $2^d$ basis vectors.
Take $J>m^{2^d}$. On a still smaller ball, for small $h$ and almost
every $x$, the arithmetic progression
\[
 H_h(x-jhv)=H_h(x)-j\Delta_{hv}H_h(x),\qquad 0\le j<J,
\]
has a repeated term, so $\Delta_{hv}H_h=0$. Dividing by $h^{d+1}$
and letting $h\to0$ gives $D_vD_{w_1}\cdots D_{w_d}\mathbf F=0$,
removing one occurrence of $D_v$. Since the inner balls can be chosen
arbitrarily close to $W$, the reduced identity holds throughout $W$.

\smallskip
\noindent\textit{A sum of functions of one variable.}
We have thus reduced matters to the identity
$D_{v_1}\cdots D_{v_r}\mathbf F=0$ for some pairwise nonparallel unit
vectors $v_i$. Let $\nu_i$ be a unit normal to $v_i$ and write
$t_i=\nu_i\cdot x$. We claim that locally one has a decomposition
\begin{equation}\label{eq:slices}
 \mathbf F(x)=\sum_{i=1}^r f_i(t_i).
\end{equation}
On a small rectangle in coordinates $(t_1,s)$, $s=v_1\cdot x$, any
test function with zero integral in $s$ for each $t_1$ is the
$s$-derivative of a compactly supported test function. Thus any
distribution with zero $s$-derivative depends only on $t_1$. This proves
the claim for $r=1$. For $r>1$ it gives
$D_{v_2}\cdots D_{v_r}\mathbf F=G(t_1)$ locally. Choose a distribution
$f_1$ such that
\[
 f_1^{(r-1)}=\frac{G}{\prod_{i>1}(\nu_1\cdot v_i)}.
\]
The denominator is nonzero, and
$D_{v_2}\cdots D_{v_r}(\mathbf F-f_1(t_1))=0$.
Induction gives~\eqref{eq:slices}.

To bound $f_i$, take a smooth density $\psi$ of mass one supported
near zero. Averaging along $v_i$ gives, in distributions,
\[
 \int\mathbf F(x+sv_i)\psi(s)\,ds
 = f_i(t_i)+\sum_{j\ne i}\int f_j(t_j+s\nu_j\cdot v_i)\psi(s)\,ds.
\]
Each integral on the right is smooth since $\nu_j\cdot v_i\ne0$.
The left-hand side is bounded, so $f_i$ is locally bounded.

\smallskip
\noindent\textit{Local invariance of the coloring.}
If $r=1$, we already have invariance in the direction $v_1$.
Suppose then that $r>1$, and take an arbitrary point as the origin.
We first consider the slices parallel to $v_1$. Writing
$x=t\nu_1+s v_1$ and setting, for $i>1$,
$g_i(s)=f_i((\nu_i\cdot v_1)s)$, we have in these coordinates
\[
 \mathbf F(t,s)=f_1(t)+U(t,s),\qquad
 U(t,s)=\sum_{i=2}^r g_i(s+c_i t),\qquad
 c_i=\frac{\nu_i\cdot\nu_1}{\nu_i\cdot v_1}.
\]
The $c_i$ are distinct since the normals are pairwise nonparallel.
By continuity of translation, $U(t,\cdot)$ varies continuously in
$L^1$ on a sufficiently small interval. For every test function
$\psi$ supported there,
\[
 \langle U(t,\cdot),\psi\rangle
 =\sum_{i=2}^r\int g_i(s)\psi(s-c_i t)\,ds
\]
is smooth in $t$.

For slices parallel to $v_i$, Fubini's theorem furnishes a set of
\emph{good} parameters of full measure on which $f_i$ is bounded
and the slice identity holds with $\mathbf F$ taking values in the
standard basis almost everywhere. For each $t$ we consider all
possible limits of $f_i(t_n)$ along sequences of good parameters
$t_n\to t$, allowing in particular constant sequences.

Consider first $i=1$. For any such limit $a$, the limiting slice
$a+U(t,\cdot)$ takes values in the standard basis almost everywhere,
by convergence in $L^1$. Now suppose that we have two distinct limits
$a\ne b$. The corresponding slices differ by the fixed nonzero
vector $a-b$. Since there is only one ordered pair of standard basis
vectors with this difference, both slices must be constant almost
everywhere. In particular, $U(t,\cdot)$ is constant almost everywhere.

\emph{Case 1. Multiple limits near zero.}
Suppose that for some $i$ two distinct limits occur at each of a
sequence of nonzero parameters tending to zero.
By relabeling, we may assume that $i=1$. From the preceding observation
we see that for any test function $\psi$ in $s$, the smooth function
$t\mapsto\langle\partial_sU(t,\cdot),\psi\rangle$ vanishes along
this sequence. Thus all its derivatives vanish at zero, since a first
nonzero Taylor coefficient would make the origin an isolated zero.
Let $d=r-1$. Taking $k$ derivatives in $t$ and a further $d-k-1$ derivatives in $s$, we obtain
\[
 0=\partial_t^k\partial_s^{d-k}U(0,\cdot)
   =\sum_{i=2}^r c_i^k g_i^{(d)},\qquad 0\le k<d .
\]
By the invertibility of the Vandermonde matrix, each $g_i^{(d)}$
vanishes. Thus on a smaller rectangle almost every slice of
$\mathbf F$ is polynomial in $s$. Since such a polynomial takes only
finitely many values almost everywhere, it is constant.

\emph{Case 2. Unique limits near zero.}
Suppose now that for each $i$ the limit is unique for all sufficiently
small $t\ne0$. By boundedness and
uniqueness, the values at good parameters converge to this limit
as the parameters tend to $t$. The same is true of the limits at
nearby parameters, by approximating each of them by a value at a
good parameter. As the limits agree with $f_i$ at good parameters,
we obtain a continuous representative on each side of zero.

The lines $t_i=0$ divide a sufficiently small disk into open sectors.
On each sector the sum in~\eqref{eq:slices} is continuous and takes
values in the standard basis almost everywhere, and hence is constant.
Consider a nonzero point of the line $t_i=0$ in the disk. All the
other terms in~\eqref{eq:slices} are continuous at this point.
Subtracting their sum from the constant colors on the two adjacent
sectors, we obtain the one-sided limits $f_i(0\pm)$.

Using the constant representative on each open sector and approaching
the origin along the rays through $x$ and $-x$, we obtain
\[
 \mathbf F(x)+\mathbf F(-x)=\sum_{i=1}^r\bigl(f_i(0+)+f_i(0-)\bigr).
\]
The right-hand side determines the unordered pair of colors, which
is therefore independent of the sector. If only one color
occurs, the coloring is locally constant. If two colors $j,\ell$
occur, align color $\ell$ in the two covering identities and
subtract. On a smaller ball we get
\[
 a_n=h_j(n)-h_\ell(n)\ne0,\qquad
 \frac{\Delta_{a_n}F_j}{|a_n|}=0.
\]
Along a subsequence $a_n/|a_n|\to v$. Passing to the limit gives
$D_vF_j=0$, and hence $D_vF_\ell=0$ since $F_j+F_\ell=1$ there.

\smallskip
\noindent\textit{From local to global.}
As $W$ was arbitrary, we have obtained a local direction of invariance
at every point. Let $B$ denote the closed set of points at which the
coloring is not essentially locally constant. As more than one color
occurs, we have $B\ne\varnothing$ by connectedness. At each point
of $B$ the direction of invariance is unique, since invariance in
two linearly independent directions would imply local constancy.

For $x\in B$, write $L_x$ for this direction. Choose a unit vector
$v$ spanning $L_x$ and put
\[
 I_x=\{s\in\R:x+sv\in B,\ L_{x+sv}=\R v\}.
\]
If $s\in I_x$, small translations along $v$ preserve the coloring on
a smaller ball about $x+sv$. Indeed, we may integrate the vanishing
directional derivative against translates of a test function in that
ball. These translations preserve essential local constancy and hence
membership in $B$. By uniqueness the direction at the translated
points is still $\R v$. Thus $I_x$ is open.

If $s_n\in I_x$ and $s_n\to s$, then $y=x+sv\in B$ since $B$ is closed.
A neighborhood of $y$ on which the coloring is invariant along $L_y$
contains $x+s_nv$ for all large $n$. Uniqueness at these points gives
$L_y=\R v$. Thus $I_x$ is closed. Since $0\in I_x$, we have $I_x=\R$.

Two such lines cannot cross, by uniqueness at the intersection.
They therefore have a common direction $L$. Off $B$ the coloring
is locally constant. Its derivative along $L$ thus vanishes locally
at every point, hence globally in distributions. This proves (i).

To prove (ii), we may assume that $S\ne\varnothing$. Take $W$ large
enough to contain $E+a$ for every $a\in S$. Retain and renumber the
colors which have positive measure in $W$. These include all the
colors occurring in $S$. On any fixed compact subset of $W$, the
discarded colors make no contribution for sufficiently large $n$.
By (i), only the normal components of the displacements affect the
covering identity. Let $\nu$ be a unit normal to $L$. Subtracting the
normal displacement of the first color from every normal displacement, we have
\[
 u_j(n)=\nu\cdot(h_j(n)-h_1(n)),\qquad
 \sum_j\tau_{u_j(n)\nu}F_j=\sum_j F_j
\]
on each such compact subset for all sufficiently large $n$.
Suppose $\eta_n=\max_j|u_j(n)|>0$ infinitely often. Pass to a
subsequence with $u_j(n)/\eta_n\to b_j$, so $b_1=0$ and
$\max_j|b_j|=1$. On test functions supported in $W$ we obtain
\[
 0=\lim_{n\to\infty}\frac{1}{\eta_n}
    \sum_j\Delta_{u_j(n)\nu}F_j
 =D_\nu\Bigl(\sum_j b_jF_j\Bigr).
\]
By (i) the sum is also invariant along $L$, hence constant on $W$.
It equals $b_j$ on each color $j$ of positive measure, contradicting
$b_1=0$ and $\max_j|b_j|=1$. Thus $u_j(n)=0$ for all $j$ and all
sufficiently large $n$, proving (ii).
\end{proof}

\end{document}